\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,graphicx,xcolor,fancyhdr}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=space]{caption}
\usepackage[unicode,bookmarksnumbered,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{18384C}
\definecolor{teal}{HTML}{00675F}
\definecolor{quiet}{HTML}{485F6B}
\hypersetup{pdftitle={From angular ambiguity to optimal force measurements in planar crystallization},
 pdfauthor={Ahmet Duman},pdfsubject={Crystallization, rotation invariants and exact discrimination designs},
 linkcolor=ink,citecolor=teal,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathcal U}
\newcommand{\E}{\mathcal E}
\newcommand{\Sdir}{\mathcal S}
\newcommand{\Tdir}{\mathcal T}
\newcommand{\ds}{d_{\mathrm s}}
\newcommand{\dt}{d_{\mathrm t}}
\newcommand{\sq}{\Lambda_{\mathrm s}}
\newcommand{\tril}{\Lambda_{\mathrm t}}
\newcommand{\eps}{\varepsilon_0}
\newcommand{\rms}{\mathrm{rms}}
\newcommand{\av}{\mathbb E}
\newcommand{\Rad}{\mathcal R}
\newcommand{\opt}{\mathrm{opt}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\arcosh}{arcosh}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.17em#1}}
\begin{document}
\raggedbottom
\thispagestyle{plain}
\phantomsection
\pdfbookmark[0]{From angular ambiguity to optimal force measurements in planar crystallization}{title}
\begin{center}
{\LARGE\bfseries\color{ink} From angular ambiguity to optimal force\\[3pt]
measurements in planar crystallization\par}
\vspace{8pt}
{\large Ahmet Duman\par}
\vspace{3pt}
{\small\color{quiet}19 December 2026\par}
\end{center}
\begin{abstract}
Two smooth, finite-range repulsions agree on the energy of every equilateral
triangular lattice and on all bond costs near the unit-density triangular
configuration. Yet one uniquely selects a square lattice and the other a
triangular lattice among periodic sets of density one. We construct such pairs
with identical angular Fourier data through order \(M\) and identical rotation
moments through degree \(r\). Under a fixed, sufficiently large Cartesian
\(C^s\) bound, \(s\ge2\), the worst ambiguity in minimum energy has sharp order
\((1+\max\{M,r\})^{-s}\). Without this bound a fixed gap is possible at
arbitrarily small \(L^p\) distance for each finite \(p\ge1\), at the cost of
exponential bandwidth in \(r\). For our alternatives the radial force at unit
separation has two phase-locked harmonics. We determine the optimal
uniform root-mean-square error radius and characterize the angular designs that
attain it. In an explicit fourth-harmonic example with unknown phase, positive
tolerance requires three readings with known baseline or four with a free
offset. Optimal tolerance requires four or six, respectively.
\end{abstract}

\section{What can a measurement decide?}\label{sec:intro}

Rotate and rescale an equilateral triangular lattice in any way. Two pair
interactions can give it exactly the same energy in every such test. At
density one, even moving each particle by up to one percent of the nearest-neighbor
spacing leaves the two costs identical on every bond. Yet at that density one
interaction uniquely favors a triangular crystal and the other a square,
each in a prescribed frame, among all periodic sets up to translation.

The example below survives two more experiments on the interaction itself.
In a common laboratory frame we give the observer angular Fourier
orders through 63 at \emph{every} separation. We also give all products of up to four
bond costs averaged over a common rotation, with arbitrary relative angles
and radii. A fifth-order product separates the laws. Alternatively, if these
are the two possible laws, one can decide between the crystals by probing
the radial force on a single isolated bond at a few angles.

Three questions arise. How accurately can the given data determine the
minimum energy? Do they determine which structure minimizes it? If two
specified laws remain possible, how should one spend a small number of
additional measurements? In the example above one Fourier coefficient connects all three. Reversing its sign selects a different equality case of a
geometric inequality. Its radial derivative determines the contrast available
to a force probe.

\subsection{Configurations and data}

Write \(u_\theta=(\cos\theta,\sin\theta)\), let \(R_\alpha\) be rotation through
\(\alpha\), and write \(\dd\mu(\alpha)=\dd\alpha/(2\pi)\) on the circle.
The class \(\U\) consists of even \(C^\infty\) functions on \(\R^2\), with
\(U(0)=1\), positive and strictly decreasing along each ray up to \(R=7/5\)
and zero at and beyond \(R\). Repulsion is radial in this sense. Forces can
have transverse components. Orientations belong to the interaction, with no
additional orientation variable at a site.

Let \(X=X_0+\Gamma\) be simple and periodic, with \(\Gamma\) any full-rank
period lattice, \(N\) distinct representatives modulo \(\Gamma\), and cell
area \(\mathcal A\). Define
\begin{equation}\label{eq:energy}
 \E_U(X)=\sum_{x\in X_0}\ \sum_{y\in X\setminus\{x\}}U(y-x),
 \qquad e(U)=\inf_{\mathcal A=N}\frac{\E_U(X)}{N}.
\end{equation}
All site counts, cell shapes and periodic images are included. The energy
counts ordered pairs. Only the point \(x\) itself is omitted. A ground state
here means a periodic minimizer at density one, with uniqueness understood up
to translation. Shape disregards an overall rotation. The distinction between
periodic equality and a limiting energy in large disks is addressed in
Appendix~\ref{sec:limits}.

For integers \(M\ge0,\ r\ge1\) we observe the functions
\begin{align}
 \widehat U_j(d)&=\int U(d u_\theta)\ee^{-\ii j\theta}\,\dd\mu(\theta),
 && |j|\le M,\quad d\ge0,\label{eq:coeff}\\
 D_l[U](z_1,\ldots,z_l)&=\int\prod_{\nu=1}^l U(R_\alpha z_\nu)\,\dd\mu(\alpha),
 && 1\le l\le r,\quad z_\nu\in\R^2.\label{eq:moment}
\end{align}
Write \(U\equiv_{M,r}V\) for equality of both data sets. The vectors in
\eqref{eq:moment} may repeat. Even \(D_2\) sees information above the cutoff
\(M\). These are exact functions of the law. Correlations of observed particle
positions are a different inverse problem.

\subsection{Main results}

For integer \(s\ge2\), impose the bound
\(\|U\|_{C^s}=\max_{|\gamma|\le s}\|\partial^\gamma U\|_\infty\le L\)
in Cartesian coordinates to obtain \(\U_{s,L}\). Let \(\Omega_{s,L}(M,r)\) be the
supremum of \(|e(U)-e(V)|\) over matching members of this class. Use
\(\Omega^{\rm st}_{s,L}\) when one must select a unique square lattice and the
other a unique equilateral triangular lattice. Fix
\[
 C=11500,\qquad k=55,\qquad \eps=9/10 .
\]

\begin{theorem}[Energy accuracy and crystal choice]\label{th:main}
For \(K=\max\{M,r\}\) and each integer \(s\ge2\), there are finite constants
\(L_s,c_s,C_s>0\) depending only on \(s\) and the fixed profiles below such that
for every \(L\ge L_s\),
\begin{equation}\label{eq:rate}
 c_s(1+K)^{-s}\le \Omega^{\rm st}_{s,L}(M,r)
 \le \Omega_{s,L}(M,r)\le C_s L(1+K)^{-s}.
\end{equation}
The upper bound holds for every nonempty class. In the lower bound let \(h\)
be the least power of four at least four with \(16h>\max\{M,20(r-1)\}\), and
let \(\delta=\eps(4/h)^s\). The pair in \eqref{eq:smooth} satisfies
\(U_-\equiv_{M,r} U_+\). Its unique periodic ground states are the square
for \(U_-\) and the equilateral triangle for \(U_+\), with
\[
 e(U_-)=4(1-\delta)/C,\qquad e(U_+)=4/C,\qquad
 \Delta=e(U_+)-e(U_-)=4\delta/C.
\]
They have equal energies on every triangular lattice at every scale and
orientation, and agree pointwise for \(|z|^2\ge1.09\). Their first unequal
rotation moment has degree \(1+\lceil16h/20\rceil\). Before any separating
observation, their minimax expected excess energy for choosing a periodic
structure is exactly \(\Delta/2\), even with a separate best rotation under
each law.
\end{theorem}

For given data, estimate the minimum by the midpoint of the range of
compatible minima. Its worst absolute error over the class is
\(\Omega_{s,L}/2\). Indeed any estimate for two indistinguishable laws
errs by at least half their gap on one of them. Taking the supremum gives
the lower bound. Thus accurate energy estimates can coexist with ambiguity
of the shape.

\paragraph{Two families.}
With a common derivative bound through order \(s\), \eqref{eq:smooth}
uses a fundamental of order \(n=16\) in the force and hides its
\(h\)-th harmonic. Its gap \(4\delta/C\) shrinks with increasing cutoffs.
The first separating degree is \(1+\lceil16h/20\rceil\) because the
common part of the \emph{potential} contains orders up to 20.

In \eqref{eq:masked} each law is still smooth, but there is no uniform
derivative bound. The gap stays at \(3.6/11500\). Here \(h\) is the least
power of four at least \(\max(16,r)\), \(n\) is chosen by \eqref{eq:spacings}
and the first separating degree is \(h+1\). Even at \(M=63,r=4\) this
means \(h=16\) and degree 17.

For the gap floor and \(L^p\) distance limit \(\zeta\) in
\eqref{eq:lpcondition}, Theorem~\ref{th:fixed} shows that the least
possible bandwidth grows exponentially in \(r\) at fixed \(M,\zeta,p\),
whereas the least number of active positive frequencies has order
\(r+\zeta^{-\min(p,2)}\) up to factors depending only on finite \(p\).
Only a few harmonics need be present, but their orders can be very far apart. The
bandwidth must also exceed \(M\), which enters additively in the upper
bound \eqref{eq:band}. The exact exponential rate remains open.

\paragraph{Additional measurements.}
Equation~\eqref{eq:example} below comes from \eqref{eq:smooth} with
\(M=63,\ r=4,\ n=16,\ h=4,\ \delta=0.9\) for every \(s\ge2\). Its first
separating degree is five. Both candidate laws are known. A probe with
unknown fixed rotation relative to the laboratory measures the radial
force on an isolated bond of unit length. Multiplication by \(C/(2k)\)
gives the readings
\begin{equation}\label{eq:example}
 y_j=15.4-14.4\cos(16\theta_j+\phi)
          +\sigma\,0.9\cos(64\theta_j+4\phi)+\eta_j ,
 \qquad \sigma\in\{-1,1\}.
\end{equation}
The two explanations may fit different phases. We also allow an unknown
constant offset in place of \(15.4\), with both amplitudes calibrated.

Table~\ref{tab:counts} gives the exact counts for angles fixed in advance
and equal weights in the root-mean-square (RMS) error. The guarantee is
strict. A midpoint defeats every decision at the sharp boundary.

\begin{table}[ht]
\centering
\caption{Minimum reading counts for \eqref{eq:example}. The smaller designs
admit the displayed conservative guarantee. Their best possible radii are
not needed.}\label{tab:counts}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Objective & Known baseline & Free offset & Guaranteed scaled RMS error \\
\midrule
Some positive radius & 3 & 4 & \(<0.09\) \\
Largest possible radius & 4 & 6 & \(<0.9/\sqrt2\)\\
\bottomrule
\end{tabular}
\end{table}

The test recovers the sign and hence the shape for these two alternatives.
The radial phase alone leaves the absolute axes ambiguous. With known phase
and baseline a single reading at an antinode of the changed harmonic has
radius \(0.9\). Neither experiment recovers an arbitrary interaction. In
the two-order example after Lemma~\ref{lem:align}, take even
\(B>\max(M,r+1)\) with \(B\ge4\) and support the bump away from unit
distance. Even the entire force curve there adds no information about the
unresolved phase.

\subsection{Relation to earlier work}\label{sec:prior}

Inverse design has produced isotropic repulsions favoring target lattices
including the square \cite{Jain}. Directional interactions and competing
angular modes also appear in studies of collective density variables and
vortex systems \cite{Martis,Ols}. Rigorous crystallization results include
sticky disks \cite{HR}, short-range potential wells \cite{Theil}, two-body
square crystallization for radial wells \cite{BDP}, and sticky disks
in an arbitrary norm \cite{BFur}. Our comparison is at prescribed density
for bounded repulsions. A single inequality has two different equality lattices,
which allows us to change the minimizer while preserving observations.

The harmonic ambiguity itself is classical. Klein and Tyler \cite{KT} and
Yellott and Iverson \cite[Sec.~2.E, Eqs.~(26)--(30)]{YI} considered a
fundamental with a harmonic of opposite signs. In the latter example, the autocorrelations
through order \(h-1\) agree. We count factors, so that order has degree
\(h\) here. A product with \(h\) fundamental factors and one opposite
high frequency then distinguishes the signs.
The phase relations used below belong to the theory of multiple correlations
and orbit recovery \cite{KI,BRW,BB,Jalard}. Incompleteness of descriptors of
atomic arrangements \cite{Poz} concerns a different unknown. Our task is to
realize ambiguity of the \emph{interaction} while proving the full
many-particle consequence of the unresolved phase.

Section~\ref{sec:distance} relates sampling to robust discrimination
design. We determine the number of equally weighted readings needed for
a uniform error guarantee and relate that guarantee to the loss from a
wrong choice. The decision uses classical Fourier extraction and a
phase-invariant product.

\section{How much of the energy is visible?}\label{sec:visibility}

\subsection{A common orientation at low orders}
Take the Fourier coefficient of \eqref{eq:moment} in the \(l\) separate
angles of \(z_\nu=d_\nu u_{\theta_\nu}\). Changing variables in each angle
gives
\begin{equation}\label{eq:sumzero}
 \ind_{\{j_1+\cdots+j_l=0\}}
       \prod_{\nu=1}^l \widehat U_{j_\nu}(d_\nu).
\end{equation}
Equality of these expressions is equivalent to equality of moments by
uniqueness of Fourier coefficients on a torus. The ability to vary the
radii independently is important.

\begin{lemma}[Alignment]\label{lem:align}
Equality of \(D_l\) through \(r\) for two members of \(\U\) permits one rotation
of the second making \(\widehat U_j=\widehat V_j\) at all radii for \(|j|\le r\).
For \(r\ge2\) one may include all even orders through \(r+1\).
\end{lemma}
\begin{proof}
The mean is known and the odd orders vanish. For \(r\ge2\), the pair
\((j,-j)\) gives equal Hermitian products at every pair of radii. Fixing
one radius with a nonzero coefficient for each active order shows that each active order satisfies
\(\widehat V_j=\ee^{2\pi\ii b_j}\widehat U_j\) with \(b_j\) independent of
radius. The active orders are the same for both functions.

For distinct active positive orders \(j,l\le r+1\), set \(g=\gcd(j,l)\).
The tuple of \(l/g\) copies of \(j\) and \(j/g\) copies of \(-l\) has length
at most \(r\), since \(g\ge2\) and \(j+l\le(r+1)+(r-1)\). Choosing nonzero
factors in \eqref{eq:sumzero} gives \(l b_j-j b_l\in g\Z\). These are the
two-frequency products of \cite{KI,BRW}. If this set of positive orders is
nonempty, write its gcd as \(d=\sum_j c_j j\) with integer \(c_j\). Set
\(\tau=\sum_j c_j b_j/d\). Then
\(l\tau-b_l=\sum_j c_j(l b_j-j b_l)/d\in\Z\) for each \(l\), as every
pairwise gcd is divisible by \(d\). Replace \(V(z)\) by
\(V(R_{-2\pi\tau}z)\). Reality gives the negative orders too.
\end{proof}

For example, with angular bandwidth bounded by an even \(B\ge4\), the
law, and hence the set of minimizing shapes, is determined up to rotation
if \(M\ge B\) or \(r\ge B-1\). This threshold for the \emph{law} is exact.
Indeed, for \(M<B\) perturb a smooth radial member of \(\U\) on an interior
annulus by a small radial bump times
\(\cos((B-2)\theta)+\cos(B\theta+\xi)\). One may take the radial member
\(\exp[-q/(R^2-q)]\), \(q=|z|^2<R^2\), continued by zero, and a nonzero
smooth bump supported where its radial derivative is strictly negative.
For small amplitude the defining conditions persist. Two values of \(\xi\)
differing by an irrational multiple of \(\pi\) cannot be aligned. The
shortest relation with nonzero net use of order \(B\) has length
\((B+(B-2))/2=B-1\). No conclusion about different minimizing shapes in
this particular example is needed. At \(B=2\) either \(M\ge2\) or \(r\ge2\)
suffices. If both fail one can vary the amplitude of a small order-two
perturbation of the same kind. At \(B=0\) the mean suffices.

\subsection{From a frequency gap to a uniform error}
For \(M\ge r\) retain the laboratory frame. Otherwise use
Lemma~\ref{lem:align}. At every radius the angular difference \(f\) now has
no coefficients through \(K=\max(M,r)\). Rotation of the interaction preserves
\(e\), since we can rotate all competitors. Even after a rotation the angular
derivative satisfies
\[
 \|f^{(s)}\|_\infty\le 2B_s L,\qquad
 B_s=\sum_{\mathcal P}(\sqrt2 R)^{|\mathcal P|},
\]
where the sum is over the set partitions of \(\{1,\ldots,s\}\).
In the chain rule each block contributes one derivative of the circular
parametrization, of \(\ell^1\) norm at most \(\sqrt2 R\).

Here is a direct Jackson estimate in the form needed \cite{Jackson}. Put
\(p=\lfloor(s+1)/2\rfloor+1\), \(m=1+\lfloor K/p\rfloor\), and normalize
\((\sin(mv/2)/\sin(v/2))^{2p}\) to integral one against \(\mu\), calling
the kernel \(J\). Its degree is \(p(m-1)\le K\). On \([-\pi,\pi]\) the
absolute sine ratio is at most \(\min\{m,\pi/|v|\}\), and at least \(2m/\pi\)
for \(|v|\le1/m\). Integrating separately on either side of \(1/m\) in
absolute value gives
\[
 \int |v|^s J(v)\,\dd\mu(v)\le J_s^{\rm app} m^{-s},\qquad
 J_s^{\rm app}=(\pi/2)^{2p}\left(\frac1{s+1}+\frac{\pi^{2p}}{2p-s-1}\right).
\]
In the \(s\)-th forward difference of \(f\) with step \(v\), every term
\(f(\theta+jv)\), \(1\le j\le s\), integrates to zero against \(J\).
Its possible frequencies in \(v\) have modulus greater than \(K\).
The whole difference is bounded by \(|v|^s\|f^{(s)}\|_\infty\) by iterated
integration. Since \(m\ge(1+K)/p\), the aligned laws satisfy
\begin{equation}\label{eq:sup}
 \|U-V\|_\infty\le H_s L(1+K)^{-s},\qquad H_s=2 B_s J_s^{\rm app} p^s .
\end{equation}

\subsection{Passing to unrestricted periods}
Mean density alone gives no upper bound on the number of interacting pairs.
We need such a bound only near the infimum. The following argument uses the
positive core, as in superstability estimates \cite{Ruelle}.

\begin{lemma}\label{lem:count}
For \(U,V\in\U\), the number \(Q_R(X)\) of ordered pairs in range per cell,
including self pairs, satisfies \(\limsup Q_R(X)/N\le147\) on every minimizing
sequence for \(U\) at density one. Consequently
\begin{equation}\label{eq:lip}
 |e(U)-e(V)|\le147\|U-V\|_\infty.
\end{equation}
\end{lemma}
\begin{proof}
For a general radius \(b\), define \(Q_b\) by including distances at most
\(b\), and let \(N_a(z)\) count the points of \(X\) within \(a\) of \(z\).
Cover the disk of radius \(a+b\) by \(J\) translates of the radius-\(a\)
disk. Integrating over the cell gives
\[
 \pi a^2 Q_b\le\int N_a N_{a+b}\le J\int N_a^2\le J\pi a^2 Q_{2a}.
\]
Indeed, unfold the sum over translates of the first site. Every center within
\(a\) of it counts the second site in \(N_{a+b}\). The middle bound follows
by Cauchy--Schwarz and periodicity and the last by overlap area. The same proof
works for a finite set with integrals over the plane.

Take \(a=1/(2R)\), \(b=R\), \(m_U=\min_{|z|\le 2a} U(z)>0\).
By radial monotonicity the minimum occurs at radius \(1/R\). A rectangular
lattice of spacings \(1/R,R\), with its shorter vector in a minimizing
direction, has energy \(2m_U\) since \(2/R>R\). Also \(J=49\) suffices by
partitioning the circumscribing square into \(7\times7\) squares of
circumradius \(\sqrt2(a+R)/7<a\). Counting the \(N\) self pairs separately gives
\[
 Q_R/N\le49\big(1+\E_U(X)/(Nm_U)\big).
\]
Take a minimizing sequence and use \(e(U)\le2m_U\). Testing \(V\) on it and
then interchanging the laws proves \eqref{eq:lip}.
\end{proof}

This proves the upper bound in Theorem~\ref{th:main} with \(C_s=147H_s\).
It also bounds the cost of a decision. Given compatible data, select any one
compatible law and a sufficiently close periodic approximation to its
infimum. With best rotation allowed, its excess energy under every other
compatible law is at most \(294 H_s L(1+K)^{-s}+o(1)\) along that sequence,
by \eqref{eq:sup}, the pair count and \eqref{eq:lip}. The estimate is uniform
over the other laws for each chosen sequence. The examples below show why
a small excess gives no guarantee of exact shape recovery.

\section{A comparison sharp for two lattices}\label{sec:geometry}

Use squared separation \(q=|z|^2\), writing \(W(q,\theta)\) for
\(W(\sqrt q\,u_\theta)\) when the variables are polar. Define
\[
 t_*=\frac{2}{\sqrt3},\qquad
 \sq=\Z^2,\qquad
 \tril=\sqrt{t_*}\,(\Z u_{\pi/12}+\Z u_{5\pi/12}).
\]
Their nearest-neighbor lines, taken modulo \(\pi\), form the two sets
\[
 \Sdir=\{0,\pi/2\},\qquad \Tdir=\{\pi/12,5\pi/12,3\pi/4\}.
\]
Let \(\ds,\dt\) be the respective angular distances from a line to these
sets, in radians. Define two tangent profiles in raw energy units,
\[
 m(q)=\ee^{k(1-q)},\qquad v(q)=\tfrac23\ee^{k(1-q/t_*)}.
\]
The contacts \(m(1)=1,\ v(t_*)=2/3\) give the same ordered sum over four
and six bonds. Their slopes give the same first variation of that sum under
a common change of area. This permits one pressure term for both lattices.

\begin{figure}[ht]
 \centering\includegraphics[width=.98\linewidth]{figures/frames.pdf}
 \caption{The two equality frames. Each shaded Delaunay triangle
 has area \(1/2\). The dashed square diagonal has
 length \(\sqrt2>R\). The two triangles have no side length in common,
 so they cannot share an edge in an equality configuration.}
 \label{fig:frames}
\end{figure}

\begin{lemma}[Two-lattice comparison]\label{lem:comparison}
Let \(W\ge0\) be even of range \(R\) and cost more than \(113\) if \(q<.999\).
Call an edge short if \(q\le1.5\). Suppose each short edge of cost at most
\(113\) satisfies one of the two conditions
\begin{align}
 \ds&<.027, & W&\ge m(q)+10^5\ds^2 ,\tag{S}\label{eq:S}\\
 \dt&<.027,\quad q\ge.999t_*, & W&\ge v(q)+10^5\dt^2 .\tag{T}\label{eq:T}
\end{align}
At every density the periodic pressure bound is
\begin{equation}\label{eq:pressure}
 \E_W(X)+4k\mathcal A\ge (4+4k)N.
\end{equation}
Equality is possible only for translates of \(\sq\) or \(\tril\), and occurs
for either lattice precisely when its nearest bonds have the stated contact
costs.
\end{lemma}

\begin{proof}
We use a signed edge term to control the area contribution of a nearly flat
triangle. A related cancellation of signed distances to supporting centers
occurs in binary disk packing \cite[Sec.~7]{BF}. Here the coefficient is
chosen to preserve a right triangle with a noninteracting hypotenuse.

\paragraph{Deletion and triangulation.}
Pass to a multiple of the period with shortest translation longer than
\(2R\). This multiplies the surplus in \eqref{eq:pressure} by the cell
index. The endpoints of a pair costing more than \(113\) represent distinct
sites in this cell. Delete all translates of one endpoint and leave
the cell unchanged. Both orders of the pair disappear, one with each
endpoint represented in the cell, even when the bond crosses a boundary.
By nonnegativity the surplus drops by more than \(226-(4+4k)=2\). Continue until no such pair remains.
An empty cell has strictly positive surplus.

A nonempty periodic set is separated and has finite covering radius \(H\).
Its empty-circle Delaunay cells form a periodic polygonal tiling. To see this,
for each \(x\in\R^2\) maximize over centers \(c\) the function
\[
 |x|^2-|x-c|^2+\operatorname{dist}(c,X)^2
    =\min_{y\in X}\big\{|y|^2+2c\cdot(x-y)\big\}.
\]
A maximum exists since the distance is bounded by \(H\). At a maximizer
\(x\) is in the convex hull of the nearest sites to \(c\). Otherwise a
separating direction increases all active terms, and only finitely many
sites matter locally. Conversely the corresponding affine function of
\(x\) attains the maximum on that hull by taking convex combinations of the
contact values. Its equality region is just the hull. Thus the cells meet
in faces. They are locally finite since their radii are at most \(H\) and
only finitely many nearby triples determine circles. Lower dimensional
faces are included in the closed polygons by local finiteness, since
locally only finitely many pairs of sites can also give segments.

Triangulate each cyclic polygon by a fan from its lexicographically first
vertex, preserving all translations. Enlarge the period again, if necessary,
to have shortest translation above \(4H\). On the quotient torus there are
\(2N\) triangles by Euler's formula and edge incidence. Here and below
\(N,\mathcal A\) refer to the current cell. We can divide the resulting
bound by the enlargement index before reversing any deletion. The two angles \(\alpha,\beta\)
opposite an edge satisfy \(\alpha+\beta\le\pi\) by the empty-circle
condition, with equality on each inserted diagonal regardless of the
number of co-circular vertices. Thus
\(\cot\alpha+\cot\beta=\sin(\alpha+\beta)/(\sin\alpha\sin\beta)\ge0\).

\paragraph{The local surplus.}
Let \(x\le y\le z\) now denote the three squared side lengths, \(D\) twice
the area, \(\alpha_q\) the angle opposite the side labeled \(q\), and
\(w=(x+y-z)/2\). Sums over labels count multiplicities. Put
\[
 b_\triangle=D-1-\tfrac14\sum_{q=x,y,z}(q-2)_+\cot\alpha_q,
 \qquad
 \Phi=\sum_{\rm sides}W+2k b_\triangle-2 .
\]
Only the sum of the corrections on the two sides of an edge has a fixed
sign. Summing gives \(\sum b_\triangle\le2(\mathcal A-N)\). Each undirected
edge contributes twice and every unused pair costs at least zero. Thus the
pressure surplus dominates \(\sum\Phi\). It remains to show \(\Phi\ge0\).

Substitution of \(D^2=xy-w^2\), \(\cot\alpha_z=w/D\) and the cyclic
formulas gives \(2D(b_\triangle+1)=2D^2-\tfrac14\sum_q
(q-2)_+(x+y+z-2q)\). Expanding the active terms yields
\begin{equation}\label{eq:area}
 2D(b_\triangle+1)=D^2+
 \begin{cases}
 D^2,&z\le2,\\
 xy-(x+y-2)w/2,&y\le2\le z,\\
 x+x(y+z-x)/4,&x\le2\le y,\\
 (x+y+z)/2,&2\le x .
 \end{cases}
\end{equation}
If the second term is nonnegative then \(b_\triangle+1\) is at least its
square root. In row two this term equals
\(xy-(x+y-2)^2/4+(x+y-2)(z-2)/4\). Only for \(x+y\ge2\)
will we discard the last summand.

\paragraph{All sides short.}
The triangle is acute since \(x,y\ge.999\). The smallest angle has cosine
\((y+z-x)/(2\sqrt{yz})\le1-.999/3\). Indeed the expression increases in
each adjacent squared length on this range, since \(y+x>z\) and \(z+x>y\).
Hence each angle is greater than \(\pi/4+.054\). As the angles are acute,
the three target lines must be pairwise more than \(\pi/4\) apart. Among
triangular lines the horizontal axis is compatible only with \(5\pi/12\),
and the vertical only with \(\pi/12\). No triangular line works with both
axes. The three sides must all obey \eqref{eq:T}.

For \(L_\triangle=(x+y+z)/(2\sqrt3)\), \(\bar q=(x+y+z)/3\),
\begin{equation}\label{eq:var}
 L_\triangle^2-D^2=\tfrac12\sum(q-\bar q)^2 .
\end{equation}
The remainder after subtracting the tangent to \(v\) at \(t_*\), divided
by \((q-t_*)^2\), equals
\(\int_0^1(1-u)v''(t_*+u(q-t_*))\,\dd u\) and decreases with \(q\).
Dropping the positive endpoint value of \(v\) bounds this quotient below by
\[
 \frac{2\{k(1.5/t_*-1)-1\}}{3(1.5-t_*)^2}>86 .
\]
The tangents sum to \(2-2k(L_\triangle-1)\). By \eqref{eq:var} and
\(L_\triangle\ge.999\), replacing \(L_\triangle\) by \(D\) costs at most
\((k/.999)\sum(q-t_*)^2\). The remainder strictly absorbs this unless
all squared lengths are \(t_*\). Equality also requires the three exact
triangular directions and costs.

\paragraph{A long side with \(y\ge1.15\).}
If \(1.5<z\le2\), \(D^2\) increases in \(x,y\) throughout the reduction
to \(x=.999,y=1.15\). Its partial derivatives are \((y+z-x)/2\) and
\((x+z-y)/2\). At those lower endpoints \(|x+y-z|\le.649\), so
\[
 D^2\ge .999(1.15)-.649^2/4=1.04354975>(1+1/k)^2.
\]
If \(y\le2\le z\), then \(x+y\ge2\) and row two of \eqref{eq:area}
gives at least the bound at \(z=2\) for \(b_\triangle+1\). For \(y\ge2\)
the last two rows have second term at least \(x(2-x/4)\) for \(x\le2\)
or at least \(3\) for \(x\ge2\). Thus \(b_\triangle>.1\) when \(y\ge2\).
In every case here \(b_\triangle>1/k\), giving strict surplus.

\paragraph{A long side with \(y<1.15\).}
Both shorter sides obey \eqref{eq:S}, since \(.999t_*>1.15\). If they
use the same line, their rays at the common vertex point nearly oppositely, since
\(2w\le x\) rules out an angle below \(.054\). Thus \(w<0\), \(D<1.15(.054)<.063\),
and \(z\ge2(.999)(1+\cos(.054))>2\). Row two has second term at least
\(.999^2-.001(1.15)>.99\), since \(x+y-2\ge-.002\)
and \(|w|\le1.15\). This keeps the adverse sign even for \(x+y<2\).
Thus \(b_\triangle+1>.99/(2D)\), giving strict surplus however flat
the triangle.

Otherwise the two legs are nearly perpendicular. Let \(A_2=(x-1)^2+(y-1)^2\)
and \(J_2\) be the sum of their squared angular errors. We have
\(D\ge.999\cos(.054)>.98\) and
\[
 D\ge (x+y)/2-A_2/(4\cdot.999)-1.5J_2 .
\]
Indeed \((x+y)/2-\sqrt{xy}=(x-y)^2/[2(\sqrt x+\sqrt y)^2]\),
and the angle error from a right angle is at most the sum of the two errors
in absolute value. A positive correction subtracted from \(D-1\) requires
\(z>2,\ w>0\). It is at most
\[
 \frac{(x+y-2-2w)w}{4D}
 \le\frac{(x+y-2)^2}{32D}\le\frac{A_2}{16\cdot.98}.
\]
Hence \(b_\triangle\ge(x+y)/2-1-.32A_2-1.5J_2\).
The tangent remainder quotient of \(m\) at one is at least
\((.5k-1)/.5^2=106\) through \(q=1.5\), by the same integral argument.
The linear terms cancel and
\[
 \Phi\ge (106-.64k)A_2+(10^5-3k)J_2 .
\]
Equality requires perpendicular unit legs in the square frame, with the
contact costs. The diagonal lies outside the range.

\paragraph{Propagation.}
Equality precludes any deletion. The equality triangles have disjoint
squared-length sets \(\{1,2\}\) and \(\{t_*\}\). The tiling is connected
across edges (join interior points by a path avoiding vertices), forcing
a single type. Each side is then an allowed nearest vector or, for the
square, the diagonal between two unit legs. Following edges from one
vertex therefore puts every site in one translate of the same lattice. Every
triangle has \(D=1\), hence \(\mathcal A=N\). Each period vector is in
the containing lattice \(\Lambda\), since translating any one site
by a period gives another site. The index \([\Lambda:\Gamma]\) equals
\(\mathcal A/\operatorname{covol}(\Lambda)=N\). Our \(N\) distinct
representatives exhaust these cosets, excluding even a periodic array
of vacancies. Conversely the next shells of the two lattices lie
beyond \(R\), so the stated contacts give equality.
\end{proof}

\subsection{A reference interaction of low angular bandwidth}\label{sec:profiles}

We build the comparison into one smooth reference \(W_0\). All decimals used
in definitions or inequalities are exact rationals. Let \(h_0(u)=\ee^{-1/u}\)
for \(u>0\) and zero otherwise, and let
\[
 S(u)=\frac{h_0(u)}{h_0(u)+h_0(1-u)}.
\]
This step is zero through zero, one from one onwards and flat at both
endpoints. With \(x=2u-1\) for \(0<u<1\),
\[
 S'(u)=\frac{2(1+x^2)}{(1-x^2)^2\cosh^2(2x/(1-x^2))}
       \le\frac{2}{1+x^2},
\]
by \(\cosh^2 y\ge1+y^2\). In particular \(S'(1/2)=2\).

\paragraph{Angular penalty.}
We need five allowed lines and a bounded degree. On the twelve-line grid set
\begin{equation}\label{eq:penalty}
 F(x)=\left(\frac{\sin(12x)}{12\sin x}\right)^2,\qquad
 I=\{0,1,5,6,9\},\qquad P(\theta)=1-\sum_{j\in I}F(\theta-j\pi/12)
\end{equation}
with removable limits filled in. Squaring the modulus of a normalized sum
of twelve exponentials gives the coefficients \((12-|l|)/144\) at orders
\(2l,\ |l|<12\). The twelve translates sum to one. Thus \(0\le P\le1\)
and \(P\) vanishes on \(\Sdir\cup\Tdir\). The grid sum
\begin{equation}\label{eq:grid}
 G_l=\sum_{j\in I}\ee^{-\ii l j\pi/6}
     =2\ind_{\{2\mid l\}}+3\ee^{-\ii l\pi/6}\ind_{\{3\mid l\}}
\end{equation}
vanishes at \(l=11\). In particular \(P\) has bandwidth 20.

Write \(d=\min(\ds,\dt)\). If \(0<d\le.045\), the nearest grid point is
selected. For each selected point there are two different omitted points at
grid distances one and at most two, respectively, by inspection of \(I\).
All seven omitted terms have numerator \(\sin^2(12d)\). Bounding their
denominators gives
\[
 P(\theta)\ge d^2\left(\frac{\sin(.54)}{.54}\right)^2
 \big\{\csc^2(\pi/12+.045)+\csc^2(\pi/6+.045)+5\big\}>17d^2 .
\]
If \(d\ge.045\) and a closest grid point is selected then
\(d\le\pi/24\) and \(P\ge7\sin^2(.54)/144\).
If a closest grid point is omitted, its term alone is at least \(4/\pi^2\)
by concavity of sine on \([0,\pi/2]\). Thus \(10500P>113\) for \(d\ge.027\).

\paragraph{Radial profiles.}
Use \(p_0(z)=\exp(z+(2-z)S(z-1))\), \(a_0(\theta)=\cos^2(6\theta)\) and
\begin{align}
 B(q)&=S((q-.999)/.0005),\qquad
 \psi(q)=S((q-.97)/.02),\qquad
 \chi(q)=1-S((q-1.6)/.36),\nonumber\\
 v_0(q)&=\tfrac23 p_0(k(1-q/t_*))
     +m(q)\big[1-S((q-1.09)/.03)\big]\nonumber\\
   &\hspace{2em}+120\big[1-S((q/t_*-.999)/.001)\big],\nonumber\\
 G(q,\theta)&=a_0m+(1-a_0)v_0+120(1-B)+10500P,\nonumber\\
 W_0(q,\theta)&=\chi\big[(1-\psi)C(1-q/128)+\psi G\big].\label{eq:reference}
\end{align}
Here \(B\) controls the inner wall. The function \(p_0\) equals the
exponential through one and is constant from two on. Between one and two
its logarithmic derivative \(1-S(z-1)+(2-z)S'(z-1)\) is positive.
The second term in \(v_0\) decreases strictly until \(1.12\) and its first
term decreases strictly for \(q>t_*(1-2/k)\), where
\(t_*(1-2/k)<1.12\). Thus \(v_0\) has
negative derivative throughout. It dominates \(m\) through \(1.09\)
by its second term. Beyond \(1.09\), \(m<.008\), and the first term alone
suffices. Indeed when \(k(1-q/t_*)>1\) it exceeds one, and otherwise its
ratio to \(m\) is \((2/3)\exp(kq(1-1/t_*))>1\).

For \(q\ge.97\), \(m<6,\ v_0<132,\ G<10752\). The core
\(C(1-q/128)\) exceeds this last bound throughout the blend \([.97,.99]\).
Consequently blending adds a nonpositive derivative to two decreasing
profiles. The cutoff \(\chi\) preserves strict decrease until \(R^2=1.96\).
The radial core ensures Cartesian smoothness at the origin. We have
\(W_0/C\in\U\) with bandwidth 20.

For \(q\le.999\) the wall or the core raises the cost above \(113\).
On a surviving short bond \(W_0=G\), \(d<.027\). Near a square line use
\(G\ge m+10500P\). Near a triangular line \(a_0\le36\dt^2\), so
\(G\ge v_0+(10500\cdot17-36\cdot132)\dt^2\). The last term of \(v_0\)
then forces \(q>.999t_*\) for a cheap triangular bond, where its first term
is exactly \(v(q)\). These are the two hypotheses of
Lemma~\ref{lem:comparison}. At \(q=1\) on \(\Sdir\) the cost is one,
and at \(q=t_*\) on \(\Tdir\) it is \(2/3\). Both lattices attain equality.

\paragraph{Where the sign will change.}
Throughout \(.999\le q\le1.09\), \(v_0=m+120+2\ee^2/3\), since
\(k(1-1.09/t_*)>2\). In this interval
\begin{equation}\label{eq:flat}
 W_0\ge m,\qquad -\partial_q W_0=km+120B'(q).
\end{equation}
Set, once and for all,
\begin{equation}\label{eq:rho}
 T(q)=\exp\{-\log(10)[1-S((q-1.005)/.085)]\},
 \qquad \rho(q)=B(q)(1-T(q))/\eps .
\end{equation}
The denominator is fixed even when we vary the contrast. Here \(\rho=B\)
through \(1.005\), then falls to zero at \(1.09\). On the fall,
\(0\le T'/T\le 2\log(10)/.085<k\), whence
\begin{equation}\label{eq:fall}
 |(\eps m\rho)'|=m[k(1-T)+T']<km.
\end{equation}

For clarity, all scalar margins above can be checked with
\(3.14159<\pi<3.14160\), \(1.154700<t_*<1.154701\), \(\log 10<2.31\),
and alternating sine and cosine bounds through degrees seven and eight
on \([0,1]\). For an exponential of \(0\le x\le5\), the positive Taylor
sum through degree 24 has remainder at most
\(x^{25}/(25!(1-x/26))\). These bounds also give the logarithm estimate by
exponentiating \(2.31\).

\section{A hidden harmonic selects the crystal}\label{sec:selection}

\subsection{A common comparison and its decision loss}
For \(0<\delta\le\eps\) put \(s_\delta(q)=\delta m(q)\rho(q)\).
The properties needed of both constructions are
\begin{equation}\label{eq:compare}
 C U_-\ge W_0-s_\delta\ge(1-\delta)W_0,\qquad
 C U_+\ge W_0+s_\delta .
\end{equation}
Require \(CU_\sigma=1+\sigma\delta\) at the square contacts and \(2/3\)
at the triangular contacts. Since \(0\le s_\delta\le\delta W_0\), it
suffices to check the outer inequalities. The two contact sums and
Lemma~\ref{lem:comparison} give
\begin{equation}\label{eq:contacts}
\begin{array}{c|cc}
 \text{ordered energy per site} & \sq & \tril\\ \hline
 U_- & 4(1-\delta)/C & 4/C\\
 U_+ & 4(1+\delta)/C & 4/C
\end{array}
\end{equation}
and no periodic competitor improves either row minimum. Equality forces
equality for \(W_0\), and the other lattice is excluded by the table.
More generally, at all densities
\begin{equation}\label{eq:allpressure}
 \E_{U_\sigma}+p_\sigma\mathcal A
 \ge (e(U_\sigma)+p_\sigma)N,\qquad
 p_-=\frac{4k(1-\delta)}{C},\quad p_+=\frac{4k}{C}.
\end{equation}

Fix a specified pair satisfying \eqref{eq:compare} and the stated contacts.
Suppose the available data coincide under its two signs. For an output \(X\) at
density one, define its loss by
\[
 \ell_\sigma(X)=\min_\beta \E_{U_\sigma}(R_\beta X)/N-e(U_\sigma).
\]
The minima exist by continuity of finite sums. The lower bound below
therefore allows the most favorable orientation separately for each true
law. The same decision value holds if the orientation has to be specified.

\begin{prop}\label{prop:loss}
For these two alternatives alone, let \(\mathbb P\) range over all laws
of periodic outputs of density one. Then
\[
 \inf_{\mathbb P}\max_{\sigma=\pm1}\av_{X\sim\mathbb P}\ell_\sigma(X)
       =\Delta/2,\qquad \Delta=4\delta/C .
\]
Deterministic outputs have the same infimum but do not attain it.
\end{prop}
\begin{proof}
The radial quantity \(B_X=\E_{s_\delta}(X)/(4\delta N)\) is independent
of orientation. By \eqref{eq:compare} and \(\E_{W_0}/N\ge4\),
\[
 \ell_-(X)\ge\Delta(1-B_X),\qquad \ell_+(X)\ge\Delta B_X.
\]
Thus \(\ell_-+\ell_+\ge\Delta\) pointwise, even for a third structure
and two different minimizing rotations. Taking expectations under the
same output distribution gives the lower bound. A fair lottery on the columns of \eqref{eq:contacts}
attains it. If the task were to report a sign with zero--one loss, the
same lottery would guess correctly with probability \(1/2\), and the
two error probabilities would sum to one for every rule. Here \(\Delta/2\)
has units of ordered energy.

For a deterministic output, equality would force \(B_X=1/2\) and equality
in both bounds. In particular an optimizing rotation would give equality
for \(W_0\), forcing \(B_X=1\) or \(0\). To approach the infimum, divide a
square torus of side \(l\) into two equal rectangles. Leave margins \(2R\)
along each boundary and fill the interiors with the two respective lattices.
Each contributes \(l^2/2+O(l)\) points by counting fundamental cells.
Dilate lengths by \(\sqrt N/l=1+O(1/l)\) to impose density one. Interactions
across the margins remain zero. Only \(O(l)\) sites lose neighbors, the
number of neighbors stays bounded, and the remaining costs converge to
their contact values. Both losses in the specified frames tend to
\(\Delta/2\), proving the claim also with rotation allowed.
\end{proof}

\subsection{The smooth pair and the first separating degree}

Choose \(h,\delta\) as in Theorem~\ref{th:main}. Define
\begin{equation}\label{eq:smooth}
 CU_\sigma(q,\theta)=W_0(q,\theta)+\delta m(q)\rho(q)
       \big[h^2(1-\cos(16\theta))+\sigma\cos(16h\theta)\big].
\end{equation}
The high frequency changes sign. The other perturbation gives both laws a
cost for moving away from the square axes. The estimate
\begin{equation}\label{eq:sine}
 |\sin(hx)|\le h|\sin x|,\qquad 1-\cos(hx)\le h^2(1-\cos x)
\end{equation}
follows by summing a geometric progression and taking a half-angle.
Consequently the bracket is at least \(-1\) for the minus sign and \(1\)
for the plus sign, with equality on the square axes. The factor \(\rho\) removes
the perturbation at the triangular contacts.
This gives \eqref{eq:compare} and the required contacts.

For \(s\ge2\) we have \(\delta h^2\le14.4\) and
\(\delta(2h^2+1)\le29.7\). On the rising interval of \(B\) the derivative
of the perturbation in \(q\) is at most
\(29.7\ee^{.055} B'+\eps km\), strictly less than \(120 B'+km\).
On the plateau and the fall only a negative bracket could increase the
derivative, by at most \(|s_\delta'|<km\) using
\eqref{eq:fall} on the fall. Elsewhere the interaction is unchanged.
Thus \eqref{eq:flat} gives strict radial decrease, and positivity follows
from \eqref{eq:compare}. The normalization and smooth cutoff are unchanged.

For an explicit regularity threshold write \(f=m\rho\) and let
\begin{align*}
 K_s'&=\sup_{j\ge1,\ j\in\Z} j^{-s}\| f(q)\cos(16j\theta)\|_{C^s},\\
 L_s&=\big(\|W_0\|_{C^s}+14.4\| f(q)(1-\cos(16\theta))\|_{C^s}
                   +\eps 4^s K_s'\big)/C .
\end{align*}
These constants are finite. Indeed, on the support annulus
\(\partial_x=2x\partial_q-yq^{-1}\partial_\theta\) and
\(\partial_y=2y\partial_q+xq^{-1}\partial_\theta\). Iteration through
order \(a\le s\) gives bounded coefficients independent of \(j\) multiplying
radial derivatives of \(f\) and at most \(a\) angular derivatives. The
extensions by zero are smooth. In particular the common term carrying
\(h^2\) is bounded even at \(s=2\), while the changed term uses
\(\delta h^s=\eps4^s\). Both norms are at most \(L_s\).
Minimality of \(h\) gives \(K/16\le h\le5K\) for \(K\ge1\). The gap
therefore has order \((1+K)^{-s}\), and one may use
\(c_s=4\eps(4/5)^s/C\) in \eqref{eq:rate}. Replacing \(\delta\) instead by
\(\eps(4/h)^2\exp(4-h)\) preserves the sign comparison for all \(h\) and
gives convergence of both laws to \(W_0/C\) in every Cartesian \(C^a\)
as \(K\to\infty\).

The sole changed order in \eqref{eq:smooth} is \(16h>M\) and all common
orders are at most 20. A tuple in \eqref{eq:sumzero} can change only if
it contains an odd number of signed changed frequencies. Their net
magnitude is at least \(16h\). At least \(\lceil16h/20\rceil\) other
factors are needed, which proves agreement through \(r\), at arbitrary
mixed radii and offsets. In fact \(16h\) is \(4\) or \(16\) modulo 20.
Write it as copies of 20 and that remainder. At \(q=1\) the raw coefficients
at \(2l\) for \(l=2,8,10\) are
\begin{equation}\label{eq:c16}
 -10500\,\frac{2(12-l)}{144}
       -\ind_{\{l=8\}}\,\frac{\delta h^2}{2} .
\end{equation}
They are nonzero by \eqref{eq:grid}, and the changed coefficient is
\(\sigma\delta/2\). Thus one copy of \(16h\) and the negatives of the
summands exhibit the first unequal product. For \(M=63,r=4\) we get
\(h=4,\delta=.9\) for every \(s\). The raw coefficient at 16 is
\(-8858/15\), giving another witness \((64,-16,-16,-16,-16)\).

Every shell of an equilateral triangular lattice splits into orbits of
rotation by \(2\pi/3\). An angular order not divisible by three sums to
zero on each orbit. This applies to \(16h\), at every scale and orientation.
The stronger local coincidence around density one uses the support in
\emph{squared} distance. Under individual displacements of at most
\(.01\sqrt{t_*}\), all squared distances remain at least
\(.98^2 t_*>1.10>1.09\). The laws and all their derivatives coincide
at every such bond. This finishes the proof of Theorem~\ref{th:main}.

\subsection{What a radial probe sees}\label{sec:probe}

For an isolated bond define the outward radial force
\(F_{\sigma,r}(d,\theta)=-\partial_d U_\sigma(d u_\theta)\).
We use the scaled reading
\begin{equation}\label{eq:force}
 Y_\sigma(q,\theta)=\frac{C}{2k}F_{\sigma,r}(\sqrt q,\theta)
                 =-\frac{\sqrt q}{k}\partial_q(CU_\sigma)(q,\theta).
\end{equation}
The ordered energy convention adds no factor of two to this single-bond
derivative. The factor two in \eqref{eq:force} comes from \(q=d^2\).
At \(q=1\), \(\rho=1,\ \rho'=B'=0\). By \eqref{eq:flat},
\begin{equation}\label{eq:wave}
 Y_\sigma(1,\theta)=1+\delta h^2-\delta h^2\cos(n\theta)
                           +\sigma\delta\cos(hn\theta),\qquad n=16.
\end{equation}
A rotation of the probe by an unknown angle \(\beta\) replaces \(n\theta\)
by \(n\theta+\phi\), with \(\phi=n\beta\). This gives
\eqref{eq:example}. Although the potential has several low harmonics,
its radial derivative at this separation has just one common nonconstant
harmonic. It provides a phase reference for the changed one.

\section{From a pair of signals to a guaranteed decision}\label{sec:distance}

In this section and the next, take \emph{any} even integer \(h\ge2\) and
known positive amplitudes \(A,b\). A design is a finite nonempty list of
phases \(\mathcal D=(t_1,\ldots,t_m)\) modulo \(2\pi\), fixed in advance,
with repetitions allowed. The observation and error norm are
\begin{equation}\label{eq:signal}
 y_j=a-A\cos(t_j+\phi)+\sigma b\cos(h(t_j+\phi))+\eta_j,\qquad
 \|\eta\|_{\rms}^2=m^{-1}\sum_j\eta_j^2.
\end{equation}
The phase \(\phi\) is unrestricted. Either \(a\in\R\) is known, or it is an
unrestricted constant common to the readings within one experiment. Opposite
signs may use different phases and, when free, different offsets. All
decision rules are allowed. No independence or noise distribution is assumed.
In \eqref{eq:wave}, \(t_j=n\theta_j,\ A=h^2 b,\ b=\delta\).

\subsection{Distance between competing explanations}
Let \(\Pi\) be the identity for a known baseline and subtraction of the sample
mean for a free one. With known baseline first subtract it. The two projected
noiseless signal sets are compact, being continuous images of a circle.
Centering realizes exactly the minimum over differences of free offsets.
The supremal uniform error radius \(\Rad(\mathcal D)\) is half the least RMS
distance between these sets. Indeed, below that radius a nearest-set rule
works, since projection is a contraction. At the radius, offsets can be
chosen to realize the minimum in the original space, and the midpoint has
both explanations. If the radius is zero even noiseless identification
fails.

Compare \(+\) at \(\phi+d\) with \(-\) at \(\phi-d\). Their projected
half-difference is
\begin{equation}\label{eq:half}
 \begin{aligned}
 &x S_\phi+y C_\phi,\qquad x=A\sin d,\quad y=b\cos(hd),\\[-1pt]
 &S_\phi=\Pi(\sin(t_j+\phi))_j,\qquad
 C_\phi=\Pi(\cos(h(t_j+\phi)))_j .
 \end{aligned}
\end{equation}
We use \(x,y\) here for two scalar coordinates. In particular,
\begin{equation}\label{eq:opt}
 \Rad_{\opt}^2:=\sup_{\mathcal D}\Rad(\mathcal D)^2
    =\tfrac12\min_d\big\{A^2\sin^2 d+b^2\cos^2(hd)\big\}>0 .
\end{equation}
For the upper bound, use equal offsets and average the unprojected squared
norm over \(\phi\) for each \(d\). The cross term has mean zero. A regular
\((2h+1)\)-gon realizes this average for every \(\phi,d\), with zero mean
for both columns, by discrete Fourier orthogonality. Positivity follows by
compactness since the two coordinates cannot vanish together.

This objective has a statistical counterpart. For the empirical design
measure, \(4\Rad^2\) is the worst, over the parameters of the positive
curve, of its least integrated squared discrepancy from the negative model.
In the terminology of Dette, Melas and Shpilev \cite[Secs.~2--3]{RT}, the
inner fit is the local \(T\)-criterion. Its optimum over designs at a fixed
positive curve is independent of the phase by translation of the design,
and of a free intercept by absorption in the rival intercept. It is positive
by \eqref{eq:opt}. Thus standardizing by this optimum gives the same maximin
design problem, restricted here to equal reading weights. Their Fourier
regression result \cite[Theorem~3.1]{T} fits lower coefficients against
specified added terms of a larger nested model. Here both signs use the
same harmonics with linked phases. Harman and M\"uller \cite[Eq.~(3) and Sec.~2.1]{HM}
use half the distance between the exact mean-response sets to bound a
correct-selection probability, then linearize for design. We keep the
nonlinear phase orbits and require uniform correctness, including a
worst-case choice of any nuisance parameters.

\subsection{The fewest readings for any positive tolerance}

\begin{theorem}\label{th:positive}
For every even \(h\ge2\) and \(A,b>0\), the minimum size of a design with positive radius
is three with a known baseline and four with a free offset. With
\(\alpha=(h-1)\pi/(2h)\), the designs
\[
 (0,\pi,\alpha),\qquad(0,\pi,\alpha,-\alpha),
\]
respectively, have radius at least \(\Rad_{\opt}/(\sqrt3\,h)\).
\end{theorem}
\begin{proof}
By compactness, positive radius is equivalent to absence of a collision.
A collision occurs exactly when \(S_\phi,C_\phi\) are dependent for some
\(\phi\). One implication follows from \eqref{eq:half}. Conversely if
\(S_\phi=0\), take \(d=\pi/(2h)\). Otherwise write \(C_\phi=c S_\phi\).
Then \(A\sin d+bc\cos(hd)\) has opposite signs at \(\pm\pi/(2h)\) and hence
a zero. In projected dimensions zero and one there is always dependence.
In dimension two the determinant in any fixed basis changes sign under
\(\phi\mapsto\phi+\pi\) since \(h\) is even. Continuity gives a zero, also
covering the case of an identically zero determinant. The projected
dimensions are \(m\) and \(m-1\), proving both lower bounds.

To quantify separation for the stated designs put \(f=\cos\alpha\) and
\[
 p=x\sin\phi,\qquad \xi=y\cos(h\phi),\qquad
 z=x\cos\phi\sin\alpha-y\sin(h\phi)\sin(h\alpha).
\]
Since \(\cos(h\alpha)=0\), the uncentered entries are
\(p+\xi,-p+\xi,fp+z,fp-z\). Use the first three
or center all four. The squared RMS half-distances are
\[
 R_3^2=\frac{2p^2+2\xi^2+(fp+z)^2}{3},\qquad
 R_4^2=\frac{p^2+z^2}{2}+\frac{(\xi-fp)^2}{4}.
\]
Both satisfy \(6R_j^2\ge p^2+\xi^2+z^2\). Subtracting the right side gives,
respectively,
\[
 (z+2fp)^2+(3-2f^2)p^2+3\xi^2,\qquad
 (\xi-3fp)^2/2+(2-3f^2)p^2+2z^2,
\]
nonnegative since \(f^2\le1/2\).

It remains to bound the Gram matrix \(G\) of the map \((x,y)\mapsto(p,\xi,z)\)
from below by \(\beta I\), \(\beta=h^{-2}\). With
\(u=\sin^2\phi,\ v=\cos^2(h\phi),\ c=\sin^2\alpha\), direct multiplication gives
\[
 G_{22}=1,\qquad \det G=u+c(1-u)v,\qquad
 \operatorname{tr}G=2-(1-c)(1-u).
\]
For \(h=2\), substitution gives
\(\det(G-\beta I)=(1-4u)^2(3-2u)/16\ge0\).
For \(h\ge4\), if \(u\ge2\beta\) the determinant after shifting is at
least \(\beta^2\). Otherwise set \(w=1-u/(2\beta)>0\).
Applying \eqref{eq:sine} to the integer \(h/2\) gives
\(\cos(h\phi)=1-2\sin^2(h\phi/2)\ge w\).
Since \(c\ge3/4,\ 1-c=\sin^2(\pi/(2h))\ge\beta,\ 1-u\ge7/8\),
\begin{align*}
 \det(G-\beta I)
 &\ge u+\tfrac{21}{32}w^2-\beta(2-7\beta/8)+\beta^2\\
 &=\tfrac{21}{32}(w-32\beta/21)^2+\tfrac{59}{168}\beta^2.
\end{align*}
In all cases \(G_{22}-\beta>0\), proving the matrix bound. Thus
\(6R_j^2\ge(x^2+y^2)/h^2\), and minimization proves the result by
\eqref{eq:opt}.
\end{proof}

For \(A\ge hb\), \eqref{eq:sine} shows that the minimum in
\eqref{eq:opt} is achieved at \(d=0\), giving \(\Rad_{\opt}=b/\sqrt2\).
In \eqref{eq:example} the short designs therefore guarantee a radius of at
least \(0.9/(4\sqrt6)>0.09\). For a finite implementation compare
the observation with both projected curves on a uniform grid of \(16384\)
phases per sign and take the nearer one. The phase derivative has RMS norm
at most \(14.4+4(.9)=18\), so the true curve has a grid point within
\(18\pi/16384\) of its noiseless value. Since
\[
 2(.09)+18\pi/16384 < 2(.9)/(4\sqrt6),
\]
even this grid rule guarantees the indicated \(0.09\) tolerance. We make
no optimality assertion for radii among designs of those sizes.

\subsection{Which designs attain the largest radius?}

Define \(z_j=\ee^{\ii t_j}\), \(\mu_l=m^{-1}\sum_jz_j^l\), and
\begin{equation}\label{eq:lambda}
 \lambda=
 \begin{cases}
  1-|\mu_2|,&\text{known baseline},\\
  1-|\mu_1|^2-|\mu_2-\mu_1^2|,&\text{free offset}.
 \end{cases}
\end{equation}
The quantity \(\lambda/2\) is \(\min_\phi\|S_\phi\|_{\rms}^2\), obtained
by expanding the square before or after centering.

\begin{theorem}[Moment criterion]\label{th:criterion}
In both calibration settings optimality requires
\begin{equation}\label{eq:zeros}
 \mu_{2h}=\mu_{h-1}=\mu_{h+1}=0,\qquad
 \mu_h=0\quad\text{if the offset is free}.
\end{equation}
For \(A\ge hb\) these conditions together with \(A^2\lambda\ge h^2b^2\)
are necessary and sufficient. For \(0<A<hb\) the additional conditions
are \(\mu_2=0\) and, for a free offset, \(\mu_1=0\).
\end{theorem}
\begin{proof}
First take \(A\ge hb\). At \(d=0\) the uncentered squared norm in
\eqref{eq:half} must equal its phase average \(b^2/2\) at every phase,
since its minimum cannot be lower. This forces \(\mu_{2h}=0\). Under optimality any allowed
centering must leave this norm unchanged, so \(\mu_h=0\) in that case. Differentiating
the uncentered squared norm in \(d\) at its minimum \(d=0\) yields
\(\sum_j\sin(t_j+\phi)\cos(h(t_j+\phi))=0\) for every \(\phi\).
The two distinct orders \(h-1,h+1\) give the remaining zeros.

Under \eqref{eq:zeros} the sine and cosine columns at \(h\) are orthogonal,
each of mean square \(1/2\), and orthogonal to both fundamental columns.
They survive any required centering unchanged. Thus minimization over
\(\phi\) for fixed \(d\) gives
\[
 \tfrac12\{A^2\lambda\sin^2d+b^2\cos^2(hd)\}.
\]
The quadratic term at zero forces \(A^2\lambda\ge h^2b^2\).
Inequality~\eqref{eq:sine} proves sufficiency, including equality.
At \(A=hb\) one needs \(\lambda=1\), hence \(\mu_2=0\) and also
\(\mu_1=0\) for a free offset.

For \(0<A<hb\), reduce \eqref{eq:opt} by symmetry to \([0,\pi/2]\).
Points beyond \(\pi/(2h)\) cannot improve on that endpoint. On
\(0<d<\pi/(2h)\) the derivative of the expression in braces is
\[
 \sin(2d)\left[A^2-hb^2\frac{\sin(2hd)}{\sin(2d)}\right].
\]
The ratio \(2\sum_{j=1}^{h/2}\cos(2(2j-1)d)\) decreases strictly
from \(h\) to zero. Hence the bracket has a unique zero, giving the
minimizer in this interval.

Now \(xy\ne0\) in \eqref{eq:half}. Again the
uncentered squared norm must equal its mean for every \(\phi\). Its four
nonconstant orders \(2,2h,h-1,h+1\) are distinct even for \(h=2\), with
nonzero multipliers of the corresponding moments. They all vanish.
A free offset further requires the mean of the half-difference to vanish
identically, giving \(\mu_1=\mu_h=0\). Conversely these conditions realize
the average for every phase and \(d\).
\end{proof}

\section{Exact reading counts and decision rules}\label{sec:counts}

The criterion separates two requirements. The two high-frequency
quadratures must have equal norms, be orthogonal to one another and be
orthogonal to both fundamental columns. The fundamental must also
determine phase accurately enough. The first requirement is a
problem about vanishing power sums. In particular, for distinct points the
five- and six-point circle 2-designs used below are covered by Hong's
classification \cite{Hong}. We allow multiset designs and give the short
arguments. Misawa and Nishimura \cite[Prop.~3.8]{MN} study the \emph{exact}
set of vanishing orders, there \(\{2,3,4,10\}\). They exclude six
points because orders 8 and 9 would vanish too. In \eqref{eq:zeros} further zeros
are allowed, and repeated points also count as readings.

\begin{theorem}[The amplitude ratio of the crystals]\label{th:counts}
For even \(h\ge2\) and \(A=h^2 b\), the sharp radius \(b/\sqrt2\) requires
at least four readings with known baseline. Up to rotation and permutation
all optimal four-reading designs are
\begin{equation}\label{eq:four}
 0,\ \pi,\ \alpha,\ \alpha+\pi,\qquad
 \alpha=(2l+1)\pi/(2h),\quad l\in\Z .
\end{equation}
With free offset the minimum is five for \(h\equiv\pm2\pmod5\) and six
otherwise. The only optimal five-reading designs in the free case are
regular pentagons in the indicated residue classes.
\end{theorem}
\begin{proof}
The high columns from \eqref{eq:zeros} have rank two and are orthogonal to
the fundamental columns. The latter have rank two since otherwise the
\(z_j\) would agree up to signs, contradicting \(\mu_{2h}=0\). This gives
\(m\ge4\). In the free case the \(z_j^h\) have at least three distinct
values. A zero mean supported on two points of the unit circle requires
opposite points, whose squares coincide. The constant and fundamental
columns thus have rank three, as a line meets the circle in at most two
points. They are orthogonal to the high columns, proving \(m\ge5\).
These arguments and the following necessary forms hold at all amplitude
ratios.

\paragraph{Four readings.}
For four unit numbers of sum zero, the elementary symmetric function of
degree three is the product times the conjugate sum. It also vanishes,
so the root polynomial is even and the numbers pair antipodally. Apply
this to \(z_j^{h-1}\) and \(z_j^{h+1}\). If the two pairings differ, the
original nodes, after rotation and permutation, have the form \(1,u,v,w\)
with
\[
 u^{h-1}=(w/v)^{h-1}=-1,\qquad v^{h+1}=(w/u)^{h+1}=-1 .
\]
As \(h-1,h+1\) are coprime, \(w=uv\). The vanishing of \(\mu_{2h}\)
would give \((1+u^{2h})(1+v^{2h})=0\), impossible since \(u^2,v^2\)
have odd order. Thus a single pairing works, and in each pair the original
ratio is \(-1\) by the same coprimality. Now \(\mu_{2h}=0\) gives
\eqref{eq:four}. Conversely these phases give \eqref{eq:zeros} for a
known baseline, with
\[
 \lambda=1-|\cos\alpha|\ge 1-\cos(\pi/(2h))\ge 1/h^2 .
\]
The last step follows from \(2\sin^2(\pi/(4h))\) and the chord bound on
\([0,\pi/4]\). This suffices for \(A=h^2 b\).

\paragraph{Five readings with a free offset.}
The first two power sums of \(w_j=z_j^h\) vanish. Their first two elementary
symmetric functions vanish by Newton's identities and the next two by
conjugation and multiplication by the product. Their monic polynomial
therefore has only the leading and constant terms. Reorder so
\(w_j=c\zeta^j,\ j=0,\ldots,4\), with \(\zeta=\ee^{2\pi\ii/5}\).
The cross moments in \eqref{eq:zeros} annul both Fourier coefficients at
\(\pm1\) of the list \(j\mapsto z_j\). Hence
\[
 z_j=a_0+a_2\zeta^{2j}+a_{-2}\zeta^{-2j}.
\]
Comparing the four distinct nonzero residues \(\pm2,\pm4\) in
\(|z_j|^2=1\) gives \(a_2\overline{a_{-2}}=0\) and
\(a_2\overline{a_0}+a_0\overline{a_{-2}}=0\). Only one coefficient
survives, and the constant is impossible. Thus \(\pm2h\equiv1\pmod5\).
Conversely in those cases a regular pentagon separates the residues
\(0,\pm1,\pm h\) and has \(\lambda=1\).

\paragraph{Six readings.}
Use three opposite pairs based at \(s_j=2\pi j/(3h)\), \(j=0,1,2\).
Their high phases form two copies of an equilateral triple. Antipodal
pairing annuls the odd moments. Thus \eqref{eq:zeros} holds and
\[
 \lambda=1-\tfrac13|1+2\cos(4\pi/(3h))|
       =\tfrac43\sin^2(2\pi/(3h))\ge 1/h^2
\]
by \(2\pi/(3h)\le\pi/3\) and the chord bound on \([0,\pi/2]\).
This proves sufficiency by Theorem~\ref{th:criterion}.
\end{proof}

In particular positive powers of four are \(\pm1\) modulo five and \(4\) modulo
six. Hence the six-reading minimum applies to the free-offset crystal
examples, and a \emph{regular} hexagon also attains it, by separation of
the five Fourier residues. More generally, whenever \(3\nmid h\) the
free-offset five-or-six count holds at every amplitude ratio, since the
regular hexagon has \(\lambda=1\).

The distinction matters already at \(h=6,\ A\le6b\). In the free case
optimality now needs \(\mu_1=\mu_2=0\), including at equality by
\eqref{eq:lambda}. Five readings are excluded by the pentagon argument.
For six readings the nodes themselves would be two equilateral triples
by conjugation of the first two vanishing elementary symmetric functions.
Their sixth powers take at most two values, which is impossible. For
seven nodes the elementary symmetric functions satisfy
\(e_1=e_2=e_5=e_6=0\). Newton's identities give
\(0=7\mu_6=e_3(7\mu_3)=3e_3^2\), so also \(e_3=e_4=0\).
A regular heptagon remains, violating \(\mu_7=0\). A regular octagon
separates \(0,\pm1,\pm6\), hence exactly eight readings are needed.

\subsection{An explicit decision at the sharp radius}\label{sec:decoder}

For four readings in \eqref{eq:four}, use the phase as subscript and put
\[
 D_s=(y_{s+\pi}-y_s)/2,\quad J_s=(y_{s+\pi}+y_s)/2-a,\qquad s=0,\alpha.
\]
The pair differences and centered averages give the estimates
\begin{equation}\label{eq:fourrule}
 u=D_0+\ii\,\frac{D_0\cos\alpha-D_\alpha}{\sin\alpha},
 \qquad v=J_0-\ii\sin(h\alpha)J_\alpha .
\end{equation}
For a regular \(m\)-gon separating \(0,\pm1,\pm h\) use
\begin{equation}\label{eq:sixrule}
 u=-\frac{2}{m}\sum_j y_j\ee^{-\ii t_j},\qquad
 v=\frac{2}{m}\sum_j y_j\ee^{-\ii h t_j}.
\end{equation}
In particular this works for \(m=6,h=4\). On that grid the high order
aliases to \(-2\), so the extraction is, up to conjugation and signs, the
two-bin phase-shifting calculation of Liu et al.\ \cite[Eqs.~(9)--(11),
(21)--(22)]{Liu}. Their projected patterns use temporal bins 1 and 2 independently of the
spatial frequency ratio. Here one angular increment sets both phases.

The noiseless estimates are \(u_*=A\ee^{\ii\phi}\),
\(v_*=\sigma b\ee^{\ii h\phi}\). Return the sign of
\begin{equation}\label{eq:decoder}
 \operatorname{Re}(v\,\overline u^{\,h}).
\end{equation}
This is the real part of the classical resonance invariant
\cite[Sec.~6]{HV}. One may divide \(u\ne0\) by its modulus before taking
the power. The next estimate controls the phase error of that reference.

\begin{figure}[ht]
 \centering\includegraphics[width=.995\linewidth]{figures/decision.pdf}
 \caption{Four readings for \(h=4\), \(\alpha=3\pi/8\). Antipodal
 differences give two projections of the same fundamental vector.
 Centered pair averages give two quadratures of the changed harmonic. The
 decision compares this vector with the direction obtained by multiplying
 the estimated phase by four. The midpoint has zero high component.}
 \label{fig:decision}
\end{figure}

For \eqref{eq:fourrule} the map from the two coordinates of \(u\) to
the differences has two unit rows with inner product \(\cos\alpha\).
The map to the centered averages from \(v\) is orthogonal. The sum of
squared errors in differences and averages is \(2\|\eta\|_{\rms}^2\).
For \eqref{eq:sixrule} use discrete Fourier orthogonality. In either case
\begin{equation}\label{eq:parseval}
 2\|\eta\|_{\rms}^2\ge |v-v_*|^2+\lambda|u-u_*|^2 ,
\end{equation}
with \(\lambda=1-|\cos\alpha|\) or \(1\), respectively. More generally
under \eqref{eq:zeros}, with \(\lambda>0\), fitting both pairs of
quadratures by least squares after \(\Pi\) gives the same inequality.
The two blocks are orthogonal, and their least mean-square eigenvalues
are \(1/2\) and \(\lambda/2\).

In fact the rule realizes the exact design radius whenever
\eqref{eq:zeros} holds and \(\lambda>0\), for every \(A,b>0\).
By the distance calculation in Theorem~\ref{th:criterion},
\[
 H=2\Rad(\mathcal D)^2
    =\min_d\{\lambda A^2\sin^2d+b^2\cos^2(hd)\}.
\]
If \(u=0\) or its absolute phase error \(|\gamma|\) in \([0,\pi]\)
is at least \(\pi/2\), the second term of \eqref{eq:parseval} is at
least \(\lambda A^2\ge H\). Otherwise
\(|u-u_*|\ge A|\sin\gamma|\).
For \(|\gamma|\ge\pi/(2h)\), the second term is at least
\(\lambda A^2\sin^2(\pi/(2h))\ge H\) by testing that endpoint.
For a smaller error a wrong sign or tie requires
\(|v-v_*|\ge b\cos(h\gamma)\) by projection onto the decision axis.
Then the right side of \eqref{eq:parseval} is at least
\(\lambda A^2\sin^2\gamma+b^2\cos^2(h\gamma)\ge H\).
In all cases failure requires \(\|\eta\|_{\rms}\ge\Rad(\mathcal D)\).
For the displayed four- and six-reading rules with \(A=h^2 b\), the
decision does not use \(b\). It still works for unknown \(b\ge b_0>0\)
at radius \(b_0/\sqrt2\), provided the four-reading baseline is known
or the offset is removed as in \eqref{eq:sixrule}.

For either optimal grid of Table~\ref{tab:angles} the noiseless midpoint
at a common phase is exactly \(y_j=a-A\cos(t_j+\phi)\). Each sign reaches
it with errors \(-\sigma b\cos(h(t_j+\phi))\) of RMS \(b/\sqrt2\), since
\(\mu_{2h}=0\). This explains the strict inequality in Table~\ref{tab:counts}.

For the pair \eqref{eq:smooth} the ordered energy difference is
\(4\delta/C\) and the inverse of the single-bond scaling
\eqref{eq:force} is \(2k/C\). The optimal radius in unscaled radial force is
\(\Rad_F=(2k/C)\delta/\sqrt2\), so
\begin{equation}\label{eq:bridge}
 \boxed{\displaystyle \Delta=\frac{2\sqrt2}{k}\,\Rad_F .}
\end{equation}
This identity uses the specific contact values and slopes of our profiles.
It is not a general relation between ground-state energies and forces.
For \eqref{eq:example} the gap is \(0.0003130434783\), the scaled radius
\(0.6363961031\), and \(\Rad_F=0.0060872671\), rounded. At a midpoint
allowed by the sharp boundary a worst-case adversary can again present the
same data under either law. The minimax expected structural loss is then
\(\Delta/2\) by Proposition~\ref{prop:loss}, while below the boundary
a correct decision has zero shape loss.

\subsection{Why five readings fail for the fourth harmonic}

\begin{theorem}\label{th:fourth}
Let \(h=4\) and \(A,b>0\). No five equal-weight readings attain
\eqref{eq:opt}, even with a known baseline. With known baseline the minimum
size is four for
\[
 A\ge \frac{4b}{\sqrt{1-\sin(\pi/8)}} ,
\]
and six otherwise. With free offset it is always six.
\end{theorem}
\begin{proof}
A regular hexagon meets every moment condition with \(\lambda=1\).
Among the four-point designs permitted by \eqref{eq:four}, the greatest
\(\lambda\) is \(1-\sin(\pi/8)\) at \(\alpha=3\pi/8\), and none has
\(\mu_2=0\). Theorem~\ref{th:criterion} and the rank bounds thus leave
only the five-point exclusion.

Suppose five unit complex numbers have power sums \(p_3=p_5=p_8=0\),
as required by \eqref{eq:zeros}. Rotate to product one. The elementary
symmetric functions are \(x,y,\overline y,\overline x,1\). Newton's
identities give, successively from \(p_3,p_5\),
\begin{equation}\label{eq:newton}
 \overline y=xy-x^3/3,\qquad
 5x^3y=2x^5+15(|x|^2-1).
\end{equation}
In particular \(x\ne0\). Put \(u=|x|^2,\ v=x^5\).
The first identity and the second give
\(x^2\overline y=v/15+3(u-1)\). Conjugating the second instead gives
\(x^2\overline y=2u^2/5+3(u-1)v/u^3\). Thus
\[
 (1/15-3(u-1)/u^3)v=2u^2/5-3(u-1).
\]
The real coefficient and right side cannot both vanish. This would require
\(u^3=45(u-1)\) and \(2u^2=15(u-1)\), forcing \(u=6\), which fails the
second equation. Therefore \(v\) is real. A rotation by a fifth root of
unity makes \(x\) real while preserving product one. Then \(y\) is real
by \eqref{eq:newton}, and the first equation excludes \(x=1\). Substitution
gives
\begin{equation}\label{eq:Pstar}
 y=\frac{x^3}{3(x-1)},\qquad
 P_*(x)=x^6-6x^5+45(x-1)^2(x+1)=0 .
\end{equation}

Let \(F_8\) be the integer polynomial for \(p_8\) in the elementary
symmetric functions. For instance it is the coefficient of \(t^8\) in
\(-t E'(t)/E(t)\) with \(E(t)=\prod_j(1-z_j t)\). Its total degree is at
most eight. In characteristic two, repeated squaring gives \(p_8=p_1^8\)
as a polynomial identity, hence \(F_8\) reduces to the eighth power of its
first variable. Put \(D_*=3(X-1)\). The integer polynomial
\[
 Q_*(X)=D_*^8 F_8(X,X^3/D_*,X^3/D_*,X,1)
       \equiv (X-1)^8 X^8\pmod 2
\]
would vanish at \(x\). Because \(P_*\) is monic, a common complex root
gives a common nonconstant monic integer factor by Gauss's lemma. It
remains nonconstant modulo two, impossible since \(P_*(0)=45\) and
\(P_*(1)=-5\) are odd. No distinctness of the five nodes was assumed.
\end{proof}

Thus adding a reading can destroy optimality at a prescribed radius.
With \(m\) readings the adversary has Euclidean budget \(\sqrt m\) times
the RMS allowance. Ignoring the new reading leaves the first four facing
a larger budget. Allowing zero weight would define another problem.

\begin{cor}[Six readings with a free offset]\label{cor:six}
At \(h=4\) the only optimal six-reading designs with a free offset,
up to rotation and permutation, are the regular hexagon and the three
antipodal pairs based at \(0,\pi/6,\pi/3\). The first works for every
\(A,b>0\), the second precisely for \(A\ge4\sqrt3\,b\).
\end{cor}
\begin{proof}
The six fourth powers have first two power sums zero. Conjugation as in the
five-point case makes their monic polynomial a quadratic in \(X^3\).
They are two equilateral triples, possibly coincident. Let
\(\omega=\ee^{2\pi\ii/3}\). Since \(\omega^4=\omega\), after rotation and
reordering the original nodes are
\[
 u_j\omega^j,\quad s v_j\omega^j\quad (j=0,1,2),\qquad
 u_j^4=v_j^4=1,\quad |s|=1 .
\]
Put \(U=\sum u_j,\ V=\sum v_j,\ P'=\sum u_j\omega^{2j}\),
\(Q'=\sum v_j\omega^{2j}\). The third and fifth moments read
\begin{equation}\label{eq:lifts}
 \overline U+s^3\overline V=0,\qquad P'+s^5 Q'=0.
\end{equation}
The equal squared norms of \(U,V\) are \(1,5\) or \(9\), by summing
three fourth roots of unity. At norms squared 1 or 9 both sums are units
or three times units in \(\Z[\ii]\), so \(s^3\) is a fourth root of unity.

At squared norm 5 each triple consists of two copies of a unit \(u\) and
one copy of \(\pm\ii u\). Then \(P'=u(\pm\ii-1)\omega^{2j}\) for the
exceptional index \(j\), and \(Q'\) has the same form. Thus \(s^5\) is
a twelfth root of unity, so \((s^3)^5\) is a fourth root of unity. From
the first equation, \(s^3\) is a unit times \(1\) or \((3\pm4\ii)/5\),
by taking ratios of \(2\pm\ii\). The latter possibilities are excluded by
\((3+4\ii)^5=-237-3116\ii\). Hence \(s^{12}=1\) in all cases.

The two fourth-power triples therefore coincide. Let \(D_j\) be the sum
of the two nodes of fourth power \(\omega^j\). The third and fifth moments
now give \(\sum\omega^j\overline{D_j}=\sum\omega^jD_j=0\), so all \(D_j\)
are equal. A nonzero sum of two unit numbers determines their product by
division by its conjugate and hence determines the unordered pair.
This would give the same fourth power at all three indices. Thus \(D_j=0\)
for every \(j\).

We have three antipodal pairs \(\pm u_j\omega^j\). The three signs
\(u_j^2\) can be cycled by rotation and reversed together by a quarter
turn. This leaves the two classes represented in the statement, with
\(\mu_1=0\) and \(|\mu_2|=0,2/3\) respectively. Apply Theorem~\ref{th:criterion} for the thresholds.
\end{proof}

\subsection{When a gain also moves the baseline}

\begin{prop}[Linked gain]\label{prop:gain}
Suppose \(h=4,\ A=16b,\ a=\kappa b\), where
\(\kappa=16+1/\eps\) is known but \(b\in[b_0,b_1]\) with
\(0<b_0<b_1\) is unknown. Opposite explanations can have different
gains. The sharp radius is \(b_0/\sqrt2\) and the minimum size attaining
it is six.
\end{prop}
\begin{proof}
Restricting both gains to \(b_0\) gives the upper bound and excludes
five or fewer readings except for the four-point class \eqref{eq:four}.
A regular hexagon attains the bound by \eqref{eq:sixrule}--\eqref{eq:parseval}.
For any optimal four-point design, equal phases at gain \(b_0\) would give
squared distance \(2b_0^2\) for every phase. The two one-sided derivatives
of the squared distance in the individual gains must be nonnegative.
Dividing by \(4b_0\) and using \(\mu_3=\mu_5=\mu_8=0\) gives
\[
 \tfrac12\pm\kappa\operatorname{Re}(\mu_4\ee^{4\ii\phi})\ge0
 \quad\text{for every }\phi .
\]
This forces \(|\mu_4|\le1/(2\kappa)=9/308\), whereas \eqref{eq:four}
has \(|\mu_4|=1/\sqrt2\).
\end{proof}

\section{The angular cost of keeping the gap open}\label{sec:fixed}

Increasing the information cutoffs in \eqref{eq:smooth} reduces both the
gap and the force margin. We now keep them fixed. The idea is to control
the \emph{value} at the square contacts by an angular factor concentrated
on a small set, and the \emph{slope} there by a short radial transition.
The two roles can be separated while retaining \eqref{eq:compare}.

Let \(\mathcal B(U)\) be the largest absolute angular order active at some radius,
and \(K_+(U)\) the number of active positive orders. For a radial law set
both to zero, and allow infinity. A joint bound refers to the maximum for
the two laws. Fix \(\gamma_*=3\cdot10^{-4}\), \(1\le p<\infty\) and
\(0<\zeta\le1\). Consider matching pairs \(U\equiv_{M,r}V\) in \(\U\)
with respective unique periodic square and triangular ground states and
\begin{equation}\label{eq:lpcondition}
 g=e(V)-e(U)\ge\gamma_*,\qquad
 \|U-V\|_{L^p(\R^2)}\le\zeta .
\end{equation}
Let \(B_p\) and \(K_p\) be the least joint bandwidth and least joint
positive-order count over these pairs, as functions of \(M,r,\zeta\).

\begin{theorem}[Persistent ambiguity]\label{th:fixed}
There exist absolute \(c,c_0,C_1>0\) such that for each \(1\le p<\infty\)
there is \(c_p>0\) for which, at every \(M,r,\zeta\) as above,
\begin{align}
 \max\{M+1,c_0\ee^{cr}\zeta^{-\min(p,2)},c_p\ee^{cr}\zeta^{-p}\}
     &\le B_p\le M+\ee^{C_1 r}\zeta^{-p},\label{eq:band}\\
 K_p&\asymp_p r+\zeta^{-\min(p,2)}.\label{eq:active}
\end{align}
One and the same pair realizes both upper bounds. It has the contact
table \eqref{eq:contacts} with \(\delta=\eps\), the same triangular
coincidences as in Theorem~\ref{th:main}, and the waveform
\eqref{eq:wave} with \(\delta=\eps\) and a new order \(n\).
Here \(h\) is the least power of four at least \(\max(16,r)\).
The first separating product has degree \(h+1\). The optimal scaled
force radius is still \(\eps/\sqrt2\).
\end{theorem}

In particular \(\log(1+B_p)\) has order
\(r+\log(1+M)+p\log(1/\zeta)\) for fixed \(p\). The exponent multiplying
\(r\) is not determined. The count in \eqref{eq:active} is determined up to constant factors. The proof gives an existence construction
with very large frequencies. A small number of force readings need not
mean a small angular resolution requirement.

\subsection{A general obstruction from moments of energy}

First let \(g=e(V)-e(U)>0\) and assume only equality of \eqref{eq:moment}
through \(r\). For a periodic competitor at density one put
\(H_W(\alpha)=\E_W(R_\alpha X)/N\). Products of up to \(r\) translates
of \(H_U\) and the corresponding products for \(H_V\) have equal integrals.
This follows by expanding the finite sums and including the translations
in the individual bond angles. Along a minimizing sequence for \(U\),
eventually \(0\le H_U,H_V\le C_*=196\) by Lemma~\ref{lem:count}, and
\(H_V\ge d=e(V)\), with \(d\le2\).

Let \(T_j\) denote the Chebyshev polynomial \(T_j(\cos u)=\cos(ju)\).
Its value at \(\cosh u\) is \(\cosh(ju)\), by the same recurrence. The
polynomial
\[
 P(x)=1+T_r\big(1+2(d-x)/(C_*-d)\big)
\]
is nonnegative on \([0,C_*]\) and at most two on \([d,C_*]\).
Consequently \(\int P(H_U)\,\dd\mu=\int P(H_V)\,\dd\mu\le2\).
If \(B=\mathcal B(U)\) and \(j=K_+(U)\) are finite, the degree in angle of
\(P(H_U)\) is at most \(rB\). Equally spaced quadrature on \(rB+1\)
points including zero integrates it exactly, bounding its value at zero
by \(2(rB+1)\). Alternatively, each Fourier coefficient has magnitude at
most the mean by nonnegativity. Its order is a sum of at most \(r\)
terms selected with repetition from \(2j\) signed orders, so there are
at most \(\binom{r+2j}{2j}\) coefficients. Passing to the limit at zero gives
\begin{equation}\label{eq:cheb}
 1+\cosh\!\left(r\arcosh\!\left(1+\frac{2g}{C_*-d}\right)\right)
 \le 2\min\left\{rB+1,\binom{r+2j}{2j}\right\}.
\end{equation}
For any fixed positive gap floor this forces \(B\ge c'\ee^{c'r}\) and
\(j\ge c'r\) in the lower-energy law, with constants depending on that
floor. Indeed \(j=0\) is excluded and
\[
 \log\binom{r+2j}{2j}\le2j\log(\ee(1+r/(2j)))=o(r)
 \quad\text{if }j=o(r).
\]
Neither bound requires attainment. For \(r\ge2\), \(D_2\) forces both
laws to have the same active orders.

Even for infinite bandwidth, \(L_\theta=\sup_{b,\theta}
|\partial_\theta U(bu_\theta)|\) must grow at least exponentially with
\(r\) at a fixed gap. We have \(|H_U'|\le C_*L_\theta\) on the same sequence.
Once \(H_U(0)\le d-3g/4\), the interval
\(|\alpha|\le g/(4C_*L_\theta)\) has \(H_U\le d-g/2\).
It cannot cover the circle by the integral bound, which also excludes
\(L_\theta=0\). On this interval \(P(H_U)\) is at least
\(1+\cosh(r\arcosh(1+g/(C_*-d)))\). Integration proves the assertion.
These arguments are related to orbit norm estimates \cite{Barvinok} and
Chebyshev amplification in moment problems \cite{Anari}. The uniform pair
count allows the test to be applied even as the periods vary.

\subsection{A weighted moment estimate for nearby laws}\label{sec:weighted}

Take a matching pair of finite joint bandwidth \(B\) with gap \(g>0\)
and \(\|U-V\|_p\le\zeta\). It suffices that \(U\) have a minimizing square.
We need neither uniqueness nor attainment for \(V\). The Fourier data
force \(B\ge M+1\), since otherwise the laws coincide.
Use a minimizing square of \(U\) as angular origin. Write \(X(\alpha)\)
and \(Y(\alpha)\) for the ordered energies per particle of that lattice
dilated by \(\lambda\ge1\) and rotated by \(\alpha\), for \(U,V\)
respectively. Only four terms can contribute. We first restore the lost
density to bound
\begin{equation}\label{eq:restore}
 Y(\alpha)\ge e(V)-(1-\lambda^{-4})\pi R^2 .
\end{equation}
If \(\lambda^2\) is rational take a large square supercell with \(m\) sites,
area \(\mathcal A=m\lambda^2\) integral and side greater than \(2R\).
Insert \(\mathcal A-m\) independent uniform points and periodize.
Coincidences have probability zero. Each new ordered pair of distinct
representatives, summed over images, has expected cost
\(\mathcal A^{-1}\int_{\R^2} V\le\pi R^2/\mathcal A\) by unfolding
one uniform point, conditioning on the other when necessary. Self images
cost zero. There are at most \(\mathcal A^2-m^2\) new ordered pairs of
representatives. The expected energy per site therefore gives
\[
 e(V)\le \frac{mY(\alpha)}{\mathcal A}
       +\frac{\mathcal A^2-m^2}{\mathcal A^2}\pi R^2
 =\lambda^{-2}Y(\alpha)+(1-\lambda^{-4})\pi R^2 .
\]
Since \(Y\ge0\), this implies \eqref{eq:restore}. Continuity in \(\lambda\)
removes the rationality condition.

Put \(a=g/(8\pi R^2)\) and \(d_*=e(V)-g/2\). For
\(1\le\lambda\le1+a\), radial monotonicity and
\(1-\lambda^{-4}\le4(\lambda-1)\) give
\[
 X(0)\le d_*-g/2,\qquad Y(\alpha)\ge d_*.
\]
Write \(D=X-Y\) and \(f_\lambda(\theta)=(U-V)(\lambda u_\theta)\).
The four square terms give \(A_\lambda=\|f_\lambda\|_\infty\ge g/8\).
For \(m=2\lceil p/2\rceil\), equally spaced quadrature including a maximum gives
\[
 A_\lambda^m\le(mB+1)\int |f_\lambda|^m\,\dd\mu
 \le(mB+1)A_\lambda^{m-p}\int |f_\lambda|^p\,\dd\mu.
\]
Hence \((mB+1)\zeta^p\ge 2\pi a(g/8)^p\) by integration over the annulus.

To gain the exponential factor in \(r\), weight the Chebyshev test by
a power of the \emph{difference} of the two signals. Set \(l=(r-m)_+\),
\(N_*=\max(r,m)\), and
\[
 P_l(x)=1+T_l\big(1+2(d_*-x)/(4-d_*)\big).
\]
We claim
\begin{equation}\label{eq:weighted}
 \int P_l(X)D^m\,\dd\mu\le2\int D^m\,\dd\mu .
\end{equation}
For \(l=0\) we have \(P_0=2\), even if \(m>r\), and need no transfer.
Suppose \(l>0\), so \(m+l=r\). Expanding the four bonds in each factor
gives, for \(1\le t\le r\) and arbitrary offsets \(\beta_i\),
\[
 \int\prod_{i=1}^t X(\alpha+\beta_i)\,\dd\mu(\alpha)
 =\int\prod_{i=1}^t Y(\alpha+\beta_i)\,\dd\mu(\alpha).
\]
Each side uses just one law. At \(t=2\), Fourier transformation in the
relative offset gives \(|\widehat X_k|^2=|\widehat Y_k|^2\). Write \(S_*\)
for their common support. It contains the support of \(D\).

We can therefore express \(D\) using only translates of \(X\). For
\(N=2B+1\) and \(\tau_j=2\pi j/N\), \(0\le j<N\), set
\[
 a_j=\frac1N\sum_{k\in S_*}
          \frac{\widehat D_k}{\widehat X_k}\ee^{-\ii k\tau_j},
 \quad D=\sum_j a_j X(\,\cdot+\tau_j),\qquad
 \widetilde D=\sum_j a_j Y(\,\cdot+\tau_j).
\]
Conjugate symmetry makes \(a_j\) real. Discrete orthogonality on
\([-B,B]\cap\Z\) proves the middle identity by matching each coefficient.
The numbers \(a_j\) may depend on both laws. Once fixed they multiply
identical moment identities on the two sides. Expanding gives
\[
 \int X^iD^m\,\dd\mu=\int Y^i\widetilde D^m\,\dd\mu,
                    \qquad 0\le i\le l,
\]
since each product uses \(i+m\le r\) translates. Using all these
identities and then just \(i=0\) yields
\[
 \int P_l(X)D^m\,\dd\mu
 =\int P_l(Y)\widetilde D^m\,\dd\mu
 \le 2\int\widetilde D^m\,\dd\mu=2\int D^m\,\dd\mu .
\]
Here \(d_*\le Y\le4\) and \(m\) is even. We have used no observed mixed
moment of \(X,Y\) and need no pointwise relation between \(D,\widetilde D\).

The nonnegative integrand on the left of \eqref{eq:weighted} has degree
at most \(N_*B\). At zero we have \(|D(0)|\ge g/2\) and
\(2(d_*-X(0))/(4-d_*)\ge g/4\) since \(0<d_*\le2\). Thus quadrature
on \(N_*B+1\) nodes including zero bounds the amplified value there by
\(N_*B+1\) times the integral. Jensen's inequality on the four bonds gives
\(\int |D|^m\,\dd\mu\le4^m\int |f_\lambda|^p\,\dd\mu\), using
\(|f_\lambda|\le1\) and \(m\ge p\). Together these estimates give
\begin{equation}\label{eq:weightedbound}
 (g/2)^m\big[1+\cosh(l\arcosh(1+g/4))\big]
 \le 2(N_* B+1)4^m\int |f_\lambda|^p\,\dd\mu .
\end{equation}
Integrating against \(2\pi\lambda\,\dd\lambda\) on \([1,1+a]\) yields
\[
 B\zeta^p\ge\frac{\pi a}{N_*+1}(g/8)^m
                  \big[1+\cosh(l\arcosh(1+g/4))\big].
\]
Under \eqref{eq:lpcondition} take \(c=\tfrac12\arcosh(1+\gamma_*/4)\) in
\eqref{eq:band}, absorbing the shift by \(m\) and the linear denominator
into \(c_p\). For \(1\le p\le2\) we have \(m=2\) and the constants are
uniform. For \(p\ge2\) apply the same integrated estimate at exponent two
with \(\|U-V\|_2^2\le(\pi R^2)^{1-2/p}\zeta^2\) by H\"older. This proves
the term with absolute constant \(c_0\).

For the active count put \(j=\max(K_+(U),K_+(V))\).
The difference has zero mean and at most \(4j\) signed orders. Parseval
and Cauchy--Schwarz give \(\int|f_\lambda|^2\,\dd\mu\ge(g/8)^2/(4j)\).
For \(p\le2\) the \(p\)-th moment is at least this large because
\(|f_\lambda|\le1\). For \(p>2\) it is at least this bound to the power
\(p/2\) by monotonicity of probability-space norms. Integrating over the
same annulus gives \(j\ge c_p\zeta^{-\min(p,2)}\). Combining with
\eqref{eq:cheb} proves the lower half of \eqref{eq:active}.

\subsection{A bounded angular penalty with separated orders}

For the upper bounds fix \(h\) as in Theorem~\ref{th:fixed}, and put
\(J=2^{32h}\), \(N_0=125000h\). We will use a nonnegative angular
penalty whose side frequencies cannot supply the missing sign in a
short product. A direct penalty proportional to \(1-\cos(hn\theta)\)
would put the changed order in the common part and reveal its sign to
\(D_2\). We instead split that penalty across pairs of nearby orders.
The following list ensures that these side orders contribute an even
number of copies of the high frequency in any short relation.

\begin{lemma}\label{lem:list}
There are integers \(d_i\in[1,J]\), \(1\le i\le N_0\), with
\[
 Z_0(u)=N_0^{-1}\sum_i\cos(d_i u)\ge-3/4\qquad\text{for all }u,
\]
and with the following property. In a signed zero sum of at most \(h\)
entries from the list \(1,\ldots,20,4d_1,\ldots,4d_{N_0}\), the net
coefficient of each labeled \(d_i\) is zero. Repetitions are allowed.
\end{lemma}
\begin{proof}
Choose independent uniform integers. On \(|u|\le\pi/J\) the sum from
zero to \(J\) has nonnegative cosine sum by pairing \(j\) with \(J-j\).
Thus \(\av Z_0\ge-1/J\). For \(\pi/J\le|u|\le\pi\) the geometric sum
gives \(|\av Z_0|\le1/[J\sin(\pi/(2J))]<.65\), using
\(\sin x\ge x-x^3/6\). On \(1000J\) equally spaced angles the probability
of any absolute deviation above \(.05\) is at most
\(2000J\exp(-N_0/800)\) by the bounded-variable inequality
\cite{Hoeffding}. Indeed the logarithmic moment generating function of
a centered summand has second derivative equal to a tilted variance, at
most one for a variable of range length two. Integrating twice and applying
the exponential Markov inequality gives \(2\exp(-N_0 u^2/2)\) for a
two-sided deviation \(u\). The derivative of the deviation function has
magnitude at most \(2J\), so extending to the circle costs at most
\(2\pi/1000\).

There are at most
\[
 2^h\binom{N_0+20+h}{h}
 \le[2\ee(125001+20/h)]^h<2^{21h}
\]
signed count vectors with sum of absolute values at most \(h\), by counting unsigned
multisets first. For each with a nonzero variable coefficient, condition
on all other draws. At most one remaining value yields a zero sum. The
additional probability is at most \(2^{-11h}\), and the two failure bounds
sum to less than one.
\end{proof}

Let \(L=\lceil\zeta^{-p}\rceil\) for the rest of this construction. Choose
the least multiple \(H\) of twelve exceeding \(4hJ\). Let \(n\) be the least
multiple of four not divisible by three with
\begin{equation}\label{eq:spacings}
 n>hLH+M/h+20 .
\end{equation}
In particular \(hn-(L-1)H>M\). Define
\begin{equation}\label{eq:envelope}
 E(\theta)=8[1-\cos(hn\theta)Z_0(4\theta)],\qquad
 Z(\theta)=\left|\frac1m\sum_{j=1}^m\ee^{\ii a_j H\theta}\right|^2
 \quad(0\le a_j<L,\ a_j\in\Z).
\end{equation}
The integers \(a_j\) will be chosen below. Here \(0\le Z\le1\) and \(Z=1\)
on the square axes. Also \(0\le E\le16\) and
\(E\ge1-\cos(hn\theta)\). For nonnegative cosine use \(Z_0\le1\), and
for negative cosine use \(Z_0\ge-3/4\), giving \(E\ge2\).

\begin{lemma}\label{lem:mask}
The labels \(a_j\) can be chosen so that \(\|Z\|_{L^p(\mu)}\le4\zeta\),
with at most \(O_p(\zeta^{-\min(p,2)})\) distinct positive differences
\(a_i-a_j\).
\end{lemma}
\begin{proof}
For \(p\le2\) use all \(L\) integers once. Then \(\int Z^p\le\int Z=1/L\)
with normalized circle measure. For \(p>2\) put \(l=\lceil p\rceil\),
\(m=\lceil4l^2/\zeta\rceil\), and draw \(m\) independent uniform labels
with replacement. The mean of the complex average in \eqref{eq:envelope}
is the full \(L\)-term average. Its \(L^{2p}\) norm is at most
\(L^{-1/(2p)}\le\sqrt\zeta\) by the same integral calculation.

For the centered average, expand its absolute \(2l\)-th moment over the
draws at a fixed angle. Every index must occur at least twice in a
surviving term. At most \(m^l l^{2l}\) words occur, since one can list
\(l\) indices with padding and assign each of \(2l\) positions to a slot.
Each term has magnitude at most \(2^{2l}\) before division by \(m^{2l}\).
The centered \(L^{2p}\) norm over draws and angles is thus at most
\(2l/\sqrt m\le\sqrt\zeta\). The triangle inequality gives a realization
with \(\|Z\|_{L^p(\mu)}\le4\zeta\). Its positive differences number at
most \(m^2\).
\end{proof}

\subsection{Keeping the force while reducing the spatial difference}

Write \(s_{\eps}=\eps m(q)\rho(q)\), where \(m(q)\) is the exponential profile.
Introduce two short radial transitions
\begin{align*}
 d_w&=(k\eps h^2)^{-1},&
 w(q)&=B(q)\big[1-S((q-1+d_w)/(2d_w))\big],\\
 \tau&=(100kL)^{-1},&
 f_\tau(q)&=\eps k\tau\,\rho(q)\big[1-S((q-1+\tau)/(2\tau))\big].
\end{align*}
Both half-widths are below \(.0005\). Define the second pair by
\begin{equation}\label{eq:masked}
 \begin{split}
 C U_\sigma={}& W_0+w(1-\cos(n\theta))+\rho E+2\rho(1-Z)\\
              &+\sigma\big[Zs_{\eps}+(1-Z)f_\tau\big]\cos(hn\theta).
 \end{split}
\end{equation}
The two sign amplitudes \(s_{\eps},f_\tau\) have the same derivative at one.
This is why the factor \(Z\), which reduces the spatial difference,
disappears from the measured force.

\paragraph{Contacts and radial monotonicity.}
On the support of \(\rho\),
\(\eps m\le\eps\ee^{.055}<1\), so \(0\le s_{\eps},f_\tau\le\rho\).
At any angle, first replace \(Z\) by one in the expression.
The inequality for \(E\) gives
\(\rho E+\sigma s_{\eps}\cos(hn\theta)\ge\sigma s_{\eps}\) for both signs.
Relative to this expression the change is
\[
 (1-Z)\big[2\rho+\sigma(f_\tau-s_{\eps})\cos(hn\theta)\big]\ge0.
\]
The remaining \(w\) term is nonnegative. At square contacts \(Z=1\),
\(E=0\) and both cosines are one. At triangular contacts the perturbation
vanishes. This proves \eqref{eq:compare} and \eqref{eq:contacts} with
\(\delta=\eps\).

On the rise of \(B\), \(w=\rho=B\) and \(f_\tau=\eps k\tau B\).
The derivative of the entire addition in \eqref{eq:masked} is bounded above
by \((16+2+2+\eps\ee^{.055})B'+\eps km<120B'+km\). After the rise
both \(w\) and \(\rho\) are nonincreasing. The signed derivative has
magnitude at most \(Z|s_{\eps}'|+(1-Z)|f_\tau'|<km\) until \(1.09\).
For \(s_{\eps}\) use the plateau and \eqref{eq:fall}. For \(f_\tau\) the only
remaining transition is on \(|q-1|\le\tau\), where \(S'\le2\) gives
\(|f_\tau'|\le\eps k<km\) since \(m\ge\ee^{-.01}>\eps\).
Outside the annulus the reference is unchanged. Thus \(U_\sigma\in\U\).
At one, \(w'=-1/d_w=-k\eps h^2\), \(\rho'=0\), and
\(s_{\eps}'=f_\tau'=-k\eps\). Formula~\eqref{eq:force} gives \eqref{eq:wave}
with this \(n\) and \(\delta=\eps\).

\paragraph{The frequency test.}
Before collecting coefficients, the common nonzero orders, up to sign,
lie among
\[
 1,\ldots,20,\qquad n,\qquad aH,\qquad hn\pm4d_i ,
\]
and the changed ones among \(hn+aH\), where \(1\le a\le L-1\) for pure shifts and
\(|a|\le L-1\) for the shifted carrier.
All changed orders exceed \(M\) and none is divisible by three. Hence
the triangular lattice cancellations persist. Consider a signed zero sum
of length at most \(h\). It has the form
\[
 (c h+u)n+vH+e=0,\qquad
 |vH+e|\le h((L-1)H+4J)<n,\qquad |e|\le4hJ<H .
\]
Here \(c\) counts signed occurrences of the carrier \(hn\), including its
side orders, and \(u\) counts signed fundamentals. Thus \(ch+u=0\),
\(v=e=0\). If \(c\ne0\) then \(|u|\le h-1\), a contradiction. By
Lemma~\ref{lem:list} applied to \(e\), the two signed counts of
\(hn+4d_i,hn-4d_i\) coincide for each \(i\). Their total contribution
to \(c\) is even. Since \(c=0\), the remaining signed count is even, and
modulo two a minus sign counts exactly as a plus sign. Thus the number
of changed factors is even, including repetitions.
This proves agreement through degree \(h\) by \eqref{eq:sumzero}.

At \(q=1\) the raw coefficients at \(n,hn\) are isolated by the spacings
and equal to
\[
 -\tfrac14,\qquad
 \frac{\sigma}{2}\left[\eps\overline Z+
       (1-\overline Z)\frac{\eps k\tau}{2}\right],
 \qquad \overline Z=\int Z\,\dd\mu .
\]
Thus \((hn,-n,\ldots,-n)\) with \(h\) negative entries separates the
laws at degree \(h+1\). This calculation uses the spectrum of
\eqref{eq:masked} itself.

\paragraph{Size of the construction.}
Since \(f_\tau\le.009/L\), Lemma~\ref{lem:mask} gives
\[
 \|U_+-U_-\|_{L^p(\R^2)}
 \le\frac{2}{C}(\pi R^2)^{1/p}(4\zeta+.009/L)\le\zeta.
\]
The gap \(4\eps/C\) exceeds \(\gamma_*\). For \(j\) distinct positive
label differences there are at most \(9+2N_0+3j\) positive orders, counting
seven from the reference, one fundamental, \(2N_0\) side orders, \(j\)
pure shifts and \(1+2j\) changed orders. Finally \(H\le4hJ+12\) and \(n\)
exceeds the right side of \eqref{eq:spacings} by at most eight. Hence
\[
 hn+\max\{4J,(L-1)H\}\le M+7h^3JL\le M+\ee^{400r}\zeta^{-p},
\]
using \(h\le16r\) and \(L\le2\zeta^{-p}\).
The list lemma controls the side orders independently of the labels.
For this same list the realization in Lemma~\ref{lem:mask} satisfies the
norm and difference-count bounds together, and the spacing estimate holds
for every choice of labels. Thus a single pair meets both upper bounds
of Theorem~\ref{th:fixed}.

Neither the list lemma nor the sparse
choice of labels asserts that the frequencies are practical to generate
or realize. The sharp force margin concerns the specified separation and
known alternatives. In particular a transition of width \(2/(k\eps h^2)\)
is consistent with increasingly large derivatives.

\section{From phase shifts to bond angles}\label{sec:physical}

We return to \eqref{eq:example}. Dividing the phase shifts by \(n=16\)
gives the physical angles in Table~\ref{tab:angles}. They share one unknown
angular zero. Each reading concerns an isolated bond placed anew, with no
background forces from a crystal.

\begin{table}[ht]
\centering\small
\caption{Fixed designs for \eqref{eq:example} in degrees. The first two
use nearest-set decisions, the last two \eqref{eq:decoder}.}
\label{tab:angles}
\begin{tabular}{@{}lll@{}}
\toprule
Goal & Baseline & Physical angles \(\theta_j\) in degrees\\
\midrule
Positive radius & Known & \(0,\ 11.25,\ 4.21875\)\\
Positive radius & Free & \(0,\ 11.25,\ 4.21875,\ -4.21875\)\\
Optimal radius & Known & \(0,\ 11.25,\ 4.21875,\ 15.46875\)\\
Optimal radius & Free & \(0,\ 3.75,\ 7.5,\ 11.25,\ 15,\ 18.75\)\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Separation error.}
For \(.9995\le q\le1.005\) the entire scaled radial response
\eqref{eq:wave} is multiplied by \(\sqrt q\,\ee^{k(1-q)}\) since
\(B=\rho=1\). A single unknown \(q\) in this interval is exactly the
linked-gain setting of Proposition~\ref{prop:gain}, with
\(b(q)=\eps\sqrt q\,\ee^{k(1-q)}\) decreasing from \(b_1=b(.9995)\) to
\(b_0=b(1.005)\). The resulting optimal radius is \(b_0/\sqrt2\).
An error outside the plateau can be more serious. At \(q=.99925\),
\(B=1/2\), \(B'=4000\) and the contrast multiplier
\(\sqrt q\,m(\rho-\rho'/k)\) is negative. At \(q\ge1.09\) all contrast
vanishes.

\paragraph{Independent placement errors.}
Suppose instead \(|q_j-1|\le10^{-4}\) for every reading. Apply the
following bounds to the physical signal with baseline \(15.4\) at unit
distance. In the six-reading test an arbitrary common electronic offset
may be added \emph{after} the individual placement and sensor effects.
The scaled radial magnitude is bounded by \(30.7\sqrt{1.0001}\,\ee^{.0055}<31\) and its
\(q\)-derivative by \(31 k<1750\), using the logarithmic derivative of
the multiplier. At \(q=1\) the angular derivative is bounded by
\(.9(16^2+64)=288\) per radian. First change the angle at unit radius,
then the radius at that angle. With angular placement error at most
\(0.05^\circ\) and additive scaled RMS readout error at most \(0.20\),
the total RMS error is at most
\[
 .175+288\pi/3600+.20<.627<.9/\sqrt2 .
\]
This is a sufficient condition for the calibrated optimal designs only.

\paragraph{Sensor-axis error.}
A tilted sensor mixes in transverse force even at a correctly placed
bond. At \(q=1\), with \(\theta=\pi/48=3.75^\circ\) in the interaction
frame itself (\(\beta=0\)) and \(\sigma=+1\), the
ratio of transverse to radial magnitudes is
\[
 \frac{\big|6(120+2\ee^2/3)\sin(\pi/4)+10500P'(\pi/48)
            +.9[256\sin(\pi/3)-64\sin(4\pi/3)]\big|}
      {2k[1+.9(8-1/2)]}
 \simeq 23.87904 .
\]
Indeed the transverse component is \(-q^{-1/2}\partial_\theta U\).
Changing the physical angle by \(\pi/8\) preserves the radial phase modulo
\(2\pi\), yet at \(7\pi/48\) the same calculation gives \(48.15360\).
The reference term \(W_0\) retains angular information lost in its radial
derivative.

To obtain a bound valid for every registration, use \eqref{eq:grid} to get
\[
 \|P'\|_\infty\le\sum_{l=1}^{11}l(12-l)|G_l|/36=406/36 .
\]
Thus on \(|q-1|\le10^{-4}\) the scaled transverse magnitude is bounded by
\[
 \frac{6(120+2\ee^2/3)+10500(406/36)+288\ee^{.0055}}
      {2k\sqrt{.9999}}<1090 .
\]
An additional axis tilt of at most \(\gamma\) radians changes each scaled
reading by at most \(1090\gamma+31\gamma^2/2\). For \(0.0004^\circ\)
the combined bound is below \(.635\). This calculation separates the
direction in which the force is read from the direction of the bond.
None of the placement tolerances is asserted uniformly in \(h,n\).

\paragraph{A conditional scale comparison.}
Suppose the energy and length units are \(500k_{\rm B}T\) and
\(5\,\mu\mathrm m\) at \(T=298\,\mathrm K\). For an assumed static
stiffness \(K_{\rm trap}=115.79\,\mathrm{pN}/\mu\mathrm m\),
the optimal unscaled force radius corresponds to
\[
 10^3\,\frac{500 k_{\rm B}T}{5K_{\rm trap}}\Rad_F
 \simeq .0216\ \mathrm{nm},
\]
using numerical values in pN and \(\mu\mathrm m\) with
\(k_{\rm B}=1.380649\cdot10^{-5}\,\mathrm{pN}\,\mu\mathrm m/\mathrm K\)
\cite{SI}. For context, reanalysis of one public optical-tweezer calibration
\cite{trap} gave sample standard deviations of \(2.67\)--\(3.03\) nm
for half-differences of plateau displacements (Appendix~\ref{sec:scale}).
These are descriptive statistics of a different experiment. They do not
bound adversarial errors, predict success rates, or provide evidence for a
laboratory realization of either interaction.

The mathematical distinction is consequently quite specific. A bound on
derivatives controls the uncertainty in the energy value. Exact lattice
choice can remain ambiguous even when that uncertainty is small. For two
specified interactions the missing information can be a single sign, and
the cost of measuring that sign depends on the available angular reference
and calibration.

\appendix
\section{The boundary case of angular averaging}\label{sec:mean}

The product datum \(D_2\) separates any nonradial law from its own angular
mean, by the variance at equal arguments. When \(r=1\) there is a sharper
way to see what is lost by averaging. Only two high orders are needed.
This example concerns the energy comparison alone.

\begin{prop}\label{prop:mean}
For each \(M\) a member of \(\U\) with exactly two positive orders, both
above \(M\), has \(\sq\) as its unique periodic ground state. Its angular
mean has precisely the equilateral triangular lattices as ground states,
with unrestricted orientation. The minimum energies differ by more than
\(\gamma_*\). The minimum number of positive orders for these conclusions, with all
of them above \(M\), is one for \(M\le3\) and two for \(M\ge4\).
\end{prop}
\begin{proof}
Choose an integer \(j\ge1\) with \(4j>M\) and set
\[
 F_0(q)=10^6\exp(k(1.5-q)/t_*),\quad C_0=2.1 F_0(.97),\quad
 P_0(\theta)=\tfrac12\{\cos(4j\theta)+\cos(4(j+1)\theta)\}.
\]
Use \(\chi,\psi,B\) of \eqref{eq:reference} to define
\[
 C_0 U=\chi\big[(1-\psi)C_0(1-q/128)+\psi G_0\big],\qquad
 G_0=m+(F_0-m)(1-P_0)+120(1-B).
\]
For \(q\ge.97\) we have \(F_0/m>10^6\), by taking the ratio. Thus \(G_0\)
decreases strictly for each angle, since it is a convex combination of
\(m\) and \(2F_0-m\) plus the wall. The core exceeds \(2F_0(.97)+120\)
through the blend. This proves membership in \(\U\), also for the angular
mean \(\overline U\). On \([.999,1.5]\), \(F_0-m>999990\), and
\[
 1-P_0\ge 1-|\cos(2\theta)|=2\sin^2\ds\ge 8\ds^2/\pi^2 .
\]
Thus every surviving short side obeys \eqref{eq:S}. Only the square
attains \eqref{eq:pressure}, at normalized energy \(4/C_0\).

For the radial mean, use raw units \(W=C_0\overline U/(1.5F_0(t_*))\).
Then \(W\ge v\) on \([1,1.5]\), with equality at \(t_*\), and
\(W(1)>113\). Redo the deletion in Lemma~\ref{lem:comparison}, so every
remaining squared side exceeds one. For \(1\le x\le y\le z\le2\),
\(D,L_\triangle\ge\sqrt3/2\) by the area formula and monotonicity in the
three squared sides on this nonobtuse region. On \([1.5,2]\) even the
zero cost has remainder above the tangent to \(v\) at \(t_*\), divided
by \((q-t_*)^2\), of
\[
 \frac{2[k(q/t_*-1)-1]}{3(q-t_*)^2}
 \ \ge\ \frac{2[k(2/t_*-1)-1]}{3(2-t_*)^2}>36>k/\sqrt3 .
\]
The quotient decreases there by differentiation. Below \(1.5\) use
the bound \(86\) from the comparison proof. Identity~\eqref{eq:var}
now gives \(\Phi\ge0\), strictly unless the triangle is equilateral
at \(q=t_*\). For \(y\le2\le z\) reduce to \(z=2\) with zero cost on
that side by row two of \eqref{eq:area}. For \(y\ge2\) use the last
two rows as before. A shared edge propagates the equilateral frame,
with no preferred orientation. The ordered gap is
\((6F_0(t_*)-4)/C_0>\gamma_*\), since \(k(1-.97/t_*)<9\) and
\(\ee^9<8200\). Finally, a single order \(l>M\ge4\) imposes the symmetry
of rotation by \(2\pi/l\), which cannot preserve a square lattice.
For \(M\le3\) take \(P_0=\cos(4\theta)\) instead, since
\(2\cos^2(2\theta)-1\le|\cos(2\theta)|\). This preserves the mean and
the square contacts. A radial law cannot select a unique frame.
\end{proof}

\section{What equality means beyond one periodic cell}\label{sec:limits}

\subsection{Disk energies and finite changes}

For a finite set use \(\E_U\) for its internal ordered energy. For any
\(U\in\U\), \(e(U)\) also equals the infimum of
\(\liminf_{l\to\infty}\E_U(X\cap B_l)/|X\cap B_l|\) over locally finite
sets of centered disk density one. Here \(B_l\) is the disk of radius
\(l\). For a periodic set only \(O(l)\) points contribute boundary losses.
Conversely take a sequence of disks approaching a finite lower limit.
Cut each into half-open grid squares of side \(\sqrt l\), assigning
each point to just one square. The squares meeting
the disk have total area \(\pi l^2+O(l^{3/2})\). Give each square margins
of width \(2R\) on all sides, place the enlarged squares in one row and
repeat the resulting rectangle periodically. Its area is
\((1+o(1))|X\cap B_l|\). Scale all lengths by a factor tending to one to
impose density one. Different pieces stay out of range. Cutting can only
lower the energy, and scaling changes it by \(o(|X\cap B_l|)\) by uniform
continuity and the finite-set pair bound in Lemma~\ref{lem:count} with
\(b=2R\) and the fixed positive core. This proves equality of the infima.

For a sign law \(U_\sigma\), the pressure bound also gives a local estimate.
Let \(Y\) be finite in a compact region \(K\), and let \(K_R\) be its
closed \(R\)-neighborhood. Then
\[
 \E_{U_\sigma}(Y)\ge
 (e(U_\sigma)+p_\sigma)|Y|-p_\sigma |K_R|,
\]
where \(|K_R|\) denotes area. Indeed place \(K_R\) strictly inside a large cell
of the minimizing lattice. Translate that lattice so that at most
\(|K_R|\) sites lie in \(K_R\), by averaging. Remove those sites and
insert \(Y\) periodically. The remaining sites have outgoing cost at most
\(e(U_\sigma)\) each and do not interact with \(Y\). Apply
\eqref{eq:allpressure} and cancel their contribution.

Uniqueness fails in the disk interpretation. Removing one point from a
minimizing lattice leaves both limiting density and energy per particle
unchanged. In contrast, a nontrivial finite rearrangement of its points
at fixed number strictly increases the total energy of affected pairs for
the two sign families. Repeat the change in a large commensurate cell,
with copies of the change separated beyond range, and use periodic
uniqueness. An unchanged patch pins the translate.

\subsection{Stationary equality}

A different conclusion holds when the law of the entire configuration
is invariant under translations. We require one point per unit area in
expectation. No ergodicity or almost-sure density assumption is imposed.

\begin{prop}\label{prop:stationary}
For \(W_0/C\), the laws in \eqref{eq:smooth} and \eqref{eq:masked},
and those in Proposition~\ref{prop:mean}, the minimum expected ordered
energy per unit area over stationary simple point processes of intensity
one equals the periodic value. Minimizing laws are mixtures of uniform
translates of the corresponding minimizing lattices.
\end{prop}
\begin{proof}
Work first with \(W_0\) in raw units. Let \(\mathcal I\) be the expected
outgoing energy of sites in the half-open unit square, counting all their
neighbors. For finite \(\mathcal I\) stationarity gives expected outgoing
energy \(\mathcal I l^2\) in a square of side \(l\). Keep its sites \(Y\)
and periodize with margins \(R\), in a cell of side \(l+2R\). The internal
energy is unchanged. By \eqref{eq:pressure} and intensity one,
\[
 0\le Q_l:=\E_{W_0}(Y)+4k(l+2R)^2-(4+4k)|Y|,\qquad
 \av Q_l\le(\mathcal I-4)l^2+O(l).
\]
Hence \(\mathcal I\ge4\), including the infinite case, and uniform
translates attain it. At equality \(\av Q_l=O(l)\).

In the proof of Lemma~\ref{lem:comparison} let \(j\) be the number of
deletions and \(p_\eta\) the number of surviving triangles outside distance
\(\eta>0\) from the equality triangles, per cell. Distance is the least
maximum vertex displacement under translation and relabeling in the fixed
frames. There is \(c_\eta>0\) with
\begin{equation}\label{eq:bad}
 2j+c_\eta p_\eta\le Q_l .
\end{equation}
Indeed all long-side cases except the near-perpendicular case have uniform
strict margins. In the remaining cases the estimates control squared side
errors and angular deviations, so \(\Phi\to0\) forces convergence to an
equality triangle. If a larger cell is used, repeat the deletion pattern
and divide the counts by the index. An empty remainder needs no triangles.

The survivors are separated by \(d_0=\sqrt{.999}\). A deleted point has at
most nine survivors within \(d_0\) by packing disks of radius \(d_0/2\).
Thus at most \(10j\) original centers more than three units from the square
boundary have another point closer than \(d_0\). Independently, call any center more than three units
from the boundary deficient at tolerance \(\epsilon\) if it lacks a neighbor within
\(\epsilon\) of at least one prescribed vector in \emph{each} of the two
nearest-neighbor stars. Extra points are allowed in this test.

For sufficiently small \(\eta\), a full fan of incident triangles within
\(\eta\) of equality supplies one entire star to accuracy \(\epsilon\).
Otherwise take a failing sequence with \(\eta\to0\). The angles stay
bounded below, so a subsequence has fixed valence and converges in cyclic
order to exact triangles filling \(2\pi\). Shared lengths force one type.
In the square case a right angle joins unit legs and a \(45^\circ\) sector
joins a leg and a diagonal. Each diagonal is flanked by legs, so no leg is
missing. In the triangular case there are six \(60^\circ\) sectors.
This contradicts failure. The nearby edges have length below two, so
interior centers use only original neighbors. There are at most
\(j+3p_\eta\) deficient interior centers.

Both local counts are intrinsic to the original process. Their expectations
are proportional to the interior area by stationarity, yet bounded by
\(O_\epsilon(l)\) by \eqref{eq:bad}. Thus both have zero intensity, without
any measurable choice of triangulation. Taking a countable sequence
\(\epsilon\downarrow0\) and using local finiteness, almost surely every
site has an exact allowed star and separation at least \(d_0\). The empty
realization has probability zero by the bound on \(\av Q_l\).

If a square star occurs, a neighbor along a unit leg cannot have only a
triangular star. A required triangular neighbor in a direction within
\(30^\circ\) of the incoming leg would be a distinct site at distance
at most \(\sqrt{1+t_*-2\sqrt{t_*}\cos(\pi/6)}<d_0\) from the incoming
site. Thus a square star propagates throughout a translate of \(\sq\).
In its absence every point has the prescribed triangular star, propagating
\(\tril\). The covering radii \(1/\sqrt2,\sqrt{t_*/3}\) are below \(d_0\),
excluding extra points. Stationarity forces uniform translation modulo
the lattice conditional on its type. Finally \eqref{eq:compare} reduces
equality for each sign to equality for \(W_0\), and \eqref{eq:contacts}
excludes the unwanted component.

For Proposition~\ref{prop:mean}, take the respective raw units of its
proof. The same surplus and deletion estimates hold, with just one type
of equality triangle. For the radial law take distance to the compact
family of all rotated equality triangles. For \(z\le2\) the bound there is
\(\Phi\ge(36-k/\sqrt3)\sum(q-t_*)^2\). For \(y\le2\le z\) the same
bound at \((x,y,2)\) gives a strict uniform margin, as do the last
two area estimates for \(y\ge2\).
In the deficiency test, minimize over the star angle the largest
distance from a required endpoint to the other sites. Continuity gives the
same infimum over a countable dense set, so the test is measurable. The fan
argument and compactness then give an equilateral star in some orientation
at every site. At a star neighbor the required ray
nearest the return direction is within \(30^\circ\) of it. Its endpoint
is within \(2\sqrt{t_*}\sin(\pi/12)<d_0\) of the original site, so must
coincide with it. The orientations therefore agree modulo \(\pi/3\)
throughout the lattice and its covering radius excludes extra points.
The orientation modulo \(\pi/3\) is measurable from any nearest edge.
Conditional on this translation-invariant variable, the translation law on
the lattice torus is invariant under all rational shifts simultaneously
almost surely, by countability. Density and continuity on continuous test
functions give invariance under every shift, hence the uniform law.
The square-only case has a fixed frame throughout.
\end{proof}

\subsection{A finite-temperature consequence}

For the fixed-gap family take \(M=r,\ p=1,\ \zeta=\ee^{-r}\), and let
\(B_r\) be its actual joint bandwidth. By Theorem~\ref{th:fixed},
\(\log B_r\asymp r\). On an ordinary square \(\Lambda\) of integer side
\(l\) with \(n=l^2\), use the uniform product probability and the conventional
\emph{unordered} Hamiltonian
\[
 H_W=\sum_{i<j}W(x_i-x_j),\qquad Z_n(W)=\av\ee^{-\beta H_W},\qquad
 f_W=-\frac{\log Z_n(W)}{\beta n}.
\]
Thus \(f_W\) is the configurational excess free energy per particle.

\begin{prop}\label{prop:thermal}
As \(r\to\infty\), if \(0<\beta=o(\log B_r)\), then
\(f_{U_+}-f_{U_-}\to0\) uniformly in \(l\).
If \(\beta/\log B_r\to\infty\) and \(l\to\infty\), then the difference
tends to \(2\eps/C\).
\end{prop}
\begin{proof}
Interpolate linearly between the laws. For each interpolant \(W\),
\(\int_{\R^2}W\le I=\pi R^2\). Inserting two independent uniform points
given the other \(n-2\) costs at most \((2n-3)I/n\le2I\) in expectation.
Jensen gives \(Z_n(W)\ge\ee^{-2\beta I}Z_{n-2}(W)\) on the same square.
For any nonnegative integrable \(D\), bound the numerator of its Gibbs
pair expectation by dropping all interactions involving the two selected
particles. Their uniform mean of \(D\) is at most \(\|D\|_1/n\), so
\[
 \frac1n\left\langle\sum_{i<j}D(x_i-x_j)\right\rangle_W
 \le \tfrac12\ee^{2\beta I}\|D\|_1 .
\]
For \(n=1\) this is immediate. Differentiate \(f_W\) along the interpolation
and integrate, with \(D=|U_+-U_-|\), to obtain a difference at most
\(\tfrac12\exp(2\beta I-r)\) in absolute value.

For either endpoint \(W\), periodizing the square with margins \(R\) in
\eqref{eq:allpressure} gives \(f_W\ge e(W)/2-O(1/l)\) uniformly in \(r\).
By averaging translations of its minimizing lattice, some translate puts
at least \(n\) points in the square. Retain any \(n\). Their unordered
energy is at most \(ne(W)/2\). In \eqref{eq:masked} the gradients are
bounded by \(\exp(C_2 r)\) for an absolute \(C_2>0\). Indeed the angular
factors have bounded sums of absolute coefficients (\(Z\) has nonnegative
coefficients summing to one), all frequencies are at most exponential,
and the radial first derivatives are \(O(1+h^2)\) on a fixed annulus.

Displace each site by at most \(a=\exp(-2C_2 r)\) inside the square.
There are boundedly many neighbors per site within \(R+2a\). The energy
increase per particle is \(O(\exp(-C_2r))\). For large \(r\) the
displacement disks are disjoint and each retains area at least \(\pi a^2/4\).
The \(n!\) labelings give product probability at least
\((\pi a^2/(4\ee))^n\). Thus
\[
 f_W\le e(W)/2+O(\ee^{-C_2r})+
       \{4C_2r+\log(4\ee/\pi)\}/\beta .
\]
The second assertion follows from \eqref{eq:contacts}. This compares
scalar free energies along a sequence of interactions and does not
identify a positive-temperature phase.
\end{proof}

\section{Checks and calibration conventions}\label{sec:scale}

The proofs above use analytic inequalities and exact finite identities.
Our Python scripts repeat scalar bounds with rational enclosures,
compare the area identities coefficient by coefficient, enumerate signed
relations, test the moment transfer on finite Fourier data, and check the
polynomial reductions. The five-reading calculation also gives a
nonzero integer resultant for \(P_*,Q_*\) by a separate matrix calculation.
In the explicit spectrum, each changed degree-five multiset, up to
negation, consists of \(64\) and four negative orders. Three common
orders reach at most 60. At \(q=1\) the common positive orders are
\(4,6,8,12,16,18,20\) by \eqref{eq:grid} and \eqref{eq:c16}. In
particular the raw coefficient at 12 is \(10500/24-(120+2\ee^2/3)/4>0\).
Partitioning 64 into four of these orders gives exactly eight possibilities,
with counts \(1,1,2,3,1\) for smallest terms \(4,6,8,12,16\), respectively. The first separating degrees for \(h=4,16,64,256\) in
\eqref{eq:smooth} are \(5,14,53,206\). The checks of \eqref{eq:masked}
test the list bounds and frequency accounting, without claiming to produce
a list of practical size.

A five-point stencil at 110 decimal digits applied to the polar cost
gave maximum absolute scaled error below \(2\cdot10^{-64}\) over 288
unit-radius derivatives in \eqref{eq:smooth}. For each optimal design
in Table~\ref{tab:angles}, 50000 synthetic trials at
\((1-10^{-8})\Rad_{\opt}\) gave no wrong decisions. One in five errors
pointed toward a common midpoint. The other directions were obtained by
normalizing Gaussian vectors. At phase zero the exact squared distance of
either sign to the midpoint is \(81/200\) in scaled RMS units. Moving toward that midpoint by factors \(1-10^{-10}\) and
\(1+10^{-10}\) of its distance gave opposite decisions for both designs. For an additional 100 cases, including repeated readings and
amplitudes across the change at \(A=hb\), half the RMS distance at the predicted minimizing
phases agreed with the scalar radius formula within \(5\cdot10^{-13}\). For the two sets of 50000 trials we used one stream from Python's \texttt{random.Random} with seed 2468013579, starting with the four-reading design.
Finite trials do not prove the uniform statements.

\paragraph{Calibration calculation.}
We used the bead 3 archive of Skidmore et al.~\cite{trap}.
\begin{center}\small
\nolinkurl{calibration_optical_tweezers_08-06-2013_bead_3.zip}\\
Deposit MD5 \texttt{a5c42ce7120bf2124e08074b3e3f4db8}
\end{center}
\noindent Its sole member has the same name with \texttt{.h5} replacing
\texttt{.zip}. The deposit records
a trapped bead driven by square waves. At \(200\) kHz each \(80\) ms
period has \(16000\) samples. Use all complete periods for commands
\(d=-800,-500,500,800\) nm and split each sequence after the floor of
half its periods. The counts of complete periods are \(662,630,629,629\) in this
order, of which \(331,315,314,314\) enter training. For a window \(W\)
use detector coordinates
\[
 r(W)=\frac{(-\overline{Y}_W,-\overline{X}_W)}{10\,\overline{S}_W},
\]
where \(X,Y\) are displacement channels and \(S\) is the sum channel.
The factor ten is the stored gain. The deposit describes real-time dark
subtraction, so we apply no further dark correction. A common orthogonal change
of the two coordinates cancels from the fit below.

\pagebreak[3]
Pair samples \([6000,10000)\) and \([14000,18000)\) relative to each
period start, in zero-based indexing. The second window crosses into
the next period. Omit the final start within each half, so neither
window crosses the training boundary. For training,
pool the first and second windows separately within command before
taking ratios. With \(v_d\) the first coordinate vector minus the second
at command \(d\), the projected displacement in nm is given by
\[
 v=\frac{\sum_d d\,v_d}{\sum_d d^2},\qquad
 x(W)=r(W)\cdot v/|v|^2 .
\]
For the second half take the ratios separately for each window pair
and compute the sample standard deviation of \((x_{\rm first}-x_{\rm second})/2\)
within each command, with divisor one less than the number of pairs.

To set the illustrative stiffness, average each channel by sample index
over all training periods, take ratios and project as above. Fit the
rising or falling step on indices \(3900,\ldots,4499\) by least squares to
\(c_0+c_1\exp(-(t-t_0)_+/\tau)\), with \(t=5(i-4000)\) in microseconds,
\(|t_0|\le150,\ 5\le\tau\le5000\). Using the stored drag
\(3.91\cdot10^{-5}\,\mathrm{pN}\,\mathrm{s}/\mathrm{nm}\), the arithmetic
mean of the four fitted stiffnesses \(10^9(3.91\cdot10^{-5})/\tau\)
in \(\mathrm{pN}/\mu\mathrm m\) rounds to \(115.79\) (Table~\ref{tab:calibration}).

\begin{table}[ht]
\centering\small
\caption{One calibration recording. Fits use the training half. The sample
standard deviations use the held-out window pairs.}\label{tab:calibration}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Command & Delay & \(\tau\) & Stiffness & Test pairs & Sample SD\\
(nm) & (\(\mu\mathrm s\)) & (\(\mu\mathrm s\)) &
(\(\mathrm{pN}/\mu\mathrm m\)) & & (nm)\\
\midrule
\(-800\) & 29.47 & 329.80 & 118.56 & 330 & 2.942\\
\(-500\) & 34.40 & 327.22 & 119.49 & 314 & 3.027\\
\(500\) & 37.53 & 347.86 & 112.40 & 314 & 2.959\\
\(800\) & 33.43 & 346.88 & 112.72 & 314 & 2.666\\
\bottomrule
\end{tabular}
\end{table}

Rebuilding the 4,952 rows of voltage means from the archive reproduced
the inputs used for the fit to within \(10^{-11}\) V. A separate calculation sliced
the raw channels directly and refit all four step parameters jointly,
checking each of the 60 delay intervals of width \(5\,\mu\mathrm s\).
It reproduced Table~\ref{tab:calibration} to the precision shown.
Both fits are numerical. The 1,272 test pairs describe one recording,
with no claim of independent errors or representative noise across instruments.

\section*{Research provenance and availability}
\markboth{Research provenance and availability}{}
\phantomsection\addcontentsline{toc}{section}{Research provenance and availability}
Ahmet Duman requested and directed the investigation. OpenAI Codex was
used extensively for mathematical exploration, constructing examples,
developing proofs, testing proposed extensions, searching and comparing
the literature, programming, computation, figures, and drafting and
revising the manuscript. This included AI-generated arguments for the
smaller-sample question and further extensions of the quantitative bounds.
Separate model runs attempted to refute the geometry, harmonic analysis
and sampling results. These internal checks share a research environment.
They constitute neither external peer review nor proof-assistant
verification. This manuscript is intended for human mathematical review.

The equality question in OpenAI's triangular-lattice work \cite{OpenAI}
was an early motivation. No theorem or computation from that work is
required here, and no endorsement is implied. Appendix~\ref{sec:scale} describes the
computational checks. The source ZIP includes the Python scripts,
derived voltage means and run log in \texttt{anc/}. To run the six core
checks, use \mbox{\texttt{python3 -I -B anc/verify.py}} from the extracted
root with Python 3.10 or later. These checks use only the standard library.
The optional reanalysis requires Python 3.11 or later, additional packages
and the public recording~\cite{trap}. The file \texttt{anc/replay.json}
gives the command, tested versions and download link. Synthetic signals use only the equations in this article.

\clearpage

\end{document}